\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,top=1.0in,bottom=1.05in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage[tt=false,type1=true]{libertine}
\usepackage[varqu]{zi4}
\usepackage[libertine]{newtxmath}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{array}
\usepackage{booktabs}
\usepackage[tableposition=top,font=small,labelfont=bf,skip=0.45\baselineskip]{caption}
\usepackage{enumitem}
\usepackage{titlesec}
\usepackage{fancyhdr}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,decorations.pathreplacing,fit}

\definecolor{ink}{HTML}{1B2430}
\definecolor{accent}{HTML}{0E4D64}
\definecolor{warm}{HTML}{914216}
\definecolor{slate}{HTML}{475569}
\definecolor{softbg}{HTML}{F5F7FA}
\definecolor{rulegray}{HTML}{CBD5E1}

\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\titleformat{\section}{\large\bfseries}{\color{ink}\thesection}{0.75em}{\color{ink}}
\titleformat{\subsection}{\normalsize\bfseries}{\color{ink}\thesubsection}{0.65em}{\color{ink}}
\titleformat{\subsubsection}[runin]{\normalsize\bfseries\color{ink}}{\thesubsubsection}{0.5em}{}[.]
\titlespacing*{\section}{0pt}{1.35\baselineskip plus 0.25\baselineskip minus 0.1\baselineskip}{0.45\baselineskip}
\titlespacing*{\subsection}{0pt}{0.9\baselineskip plus 0.2\baselineskip minus 0.1\baselineskip}{0.315\baselineskip}
\titleformat{\paragraph}[runin]{\normalfont\normalsize\bfseries}{\theparagraph}{0pt}{}
\titlespacing*{\paragraph}{0pt}{0.45\baselineskip plus 0.15\baselineskip minus 0.1\baselineskip}{0.6em}
\title{\mdseries\color{ink}\Title}
\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \renewcommand{\headrulewidth}{0pt}%
  \fancyfoot[C]{\footnotesize\color{slate}\thepage}%
}

\newtheoremstyle{stierthm}{0.45\baselineskip plus 0.1\baselineskip minus 0.05\baselineskip}{0.45\baselineskip plus 0.1\baselineskip minus 0.05\baselineskip}{\itshape}{}{\bfseries\color{ink}}{.}{0.55em}{%
  \thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\textmd{(#3)}}}
\newtheoremstyle{stierdef}{0.45\baselineskip plus 0.1\baselineskip minus 0.05\baselineskip}{0.45\baselineskip plus 0.1\baselineskip minus 0.05\baselineskip}{\normalfont}{}{\bfseries\color{ink}}{.}{0.55em}{%
  \thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\textmd{(#3)}}}

\theoremstyle{stierthm}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\usepackage{etoolbox}
\makeatletter
\newif\ifstierkeep
\newcommand{\keepstatement}{\stierkeeptrue \interlinepenalty=10000 \predisplaypenalty=10000 \postdisplaypenalty=10000 \@itempenalty=10000
  \let\stierlabel\label \def\label##1{\stierlabel{##1}\ifvmode\nobreak\fi}}
\newcommand{\keeplist}{\ifstierkeep \@beginparpenalty=10000 \@endparpenalty=10000 \fi}
\AddToHook{para/after}{\ifstierkeep\addpenalty\@M\fi}
\AtBeginEnvironment{enumerate}{\keeplist}\AtBeginEnvironment{itemize}{\keeplist}
\DeclareRobustCommand{\qed}{\ifmmode\mathqed\else\leavevmode\unskip\nobreak\hbox{}\nobreak\hfill\quad\hbox{\qedsymbol}\fi}
\@secpenalty=-\@lowpenalty
\makeatother
\AtBeginEnvironment{theorem}{\keepstatement}
\AtBeginEnvironment{proposition}{\keepstatement}
\AtBeginEnvironment{lemma}{\keepstatement}
\AtBeginEnvironment{corollary}{\keepstatement}
\AtBeginEnvironment{definition}{\keepstatement}
\theoremstyle{stierdef}

\renewenvironment{abstract}{%
  \begin{center}\begin{minipage}{0.92\linewidth}%
  {\color{rulegray}\hrule height 0.5pt}\vspace{0.75em}%
  \small\noindent\textbf{\color{ink}Abstract.}\hspace{0.4em}\ignorespaces
}{%
  \par\vspace{0.75em}{\color{rulegray}\hrule height 0.5pt}%
  \end{minipage}\end{center}\vspace{0.6em}%
}

\setlist{itemsep=0.3em,topsep=0.45em,parsep=0pt}

\makeatletter
\newif\ifstierhere
\newmarks\stiersection
\newcommand{\stiermark}{%
  \ifdim\@tempskipb=0.45\baselineskip
    \marks\stiersection{\the\dimexpr1.35\stierpitch\relax}\nobreak
  \fi}
\newcommand{\stiertopsep}{%
  \begingroup
    \vbadness=\@M \vfuzz=\maxdimen
    \setbox\z@=\copy\@outputbox
    \setbox\tw@=\vsplit\z@ to\z@
    \ifdim\wd\tw@=\z@ \setbox\tw@=\vsplit\z@ to\z@ \fi
    \edef\stierfirst{\splitfirstmarks\stiersection}%
    \ifx\stierfirst\@empty\else
      \ifdim\stierfirst>\textfloatsep\textfloatsep=\stierfirst\relax\fi
    \fi
    \vskip\textfloatsep
  \endgroup}
\newskip\stierafter
\newdimen\stierpitch
\newskip\stierprior
\newcommand{\stiersave}{\stierprior=\z@skip\ifvmode\stierprior=\lastskip\fi}
\newcommand{\stierrestore}{%
  \ifdim\stierprior>\z@\vskip-\stierprior\vskip\stierprior\fi}
\newcommand{\stierpatcherror}{%
  \PackageError{stier}{Incompatible spacing commands}{Check LaTeX and titlesec versions}}
\newcommand{\stiergap}[1]{\addvspace{\dimexpr#1\relax}}
\newcommand{\stierheadspace}[1]{%
  \ifdim\lastskip=\z@
    \nobreak\vskip-\stierafter\vskip\stierafter
  \fi
  \stiergap{#1}}
\newcommand{\stierdisplayedge}{%
  \ifvmode
    \begingroup
    \edef\stierlast{\the\lastskip}\edef\stierbelow{\the\belowdisplayskip}%
    \ifx\stierlast\stierbelow
      \vskip-\lastskip\vskip0.45\baselineskip
    \fi
    \endgroup
  \fi}
\newcommand{\stiercollapse}{%
  \stierpitch=\baselineskip
  \textfloatsep=\dimexpr\textfloatsep\relax
  \floatsep=\dimexpr\floatsep\relax
  \patchcmd{\ttls@section}{1.35\baselineskip}{1.35\stierpitch}{}{\stierpatcherror}%
  \let\ttl@titlespace\stierheadspace
  \pretocmd{\ttl@straight@ii}{\stierdisplayedge}{}{\stierpatcherror}%
  \patchcmd{\ttl@straight@ii}{\addvspace}{\stiergap}{}{\stierpatcherror}%
  \patchcmd{\@cflt}{\vskip\textfloatsep}{\stiertopsep}{}{\stierpatcherror}%
  \patchcmd{\ttl@straight@ii}{\vspace}
    {\stiermark\global\stierafter\@tempskipb\addvspace}{}{\stierpatcherror}%
  \patchcmd{\@addtocurcol}{\vskip\intextsep\box}
    {\stiergap{\intextsep}\box}{}{\stierpatcherror}%
  \patchcmd{\@addtocurcol}
    {\vskip\intextsep\ifnum\outputpenalty<-\@Mii\vskip-\parskip\fi}
    {\ifnum\outputpenalty<-\@Mii\global\stierheretrue\else\vskip\intextsep\fi}
    {}{\stierpatcherror}%
  \pretocmd{\@no@pgbk}{\stiersave}{}{\stierpatcherror}%
  \apptocmd{\@no@pgbk}{\stierrestore}{}{\stierpatcherror}%
  \patchcmd{\end@float}{\@endfloatbox}{\@endfloatbox\stiersave}{}{\stierpatcherror}%
  \apptocmd{\end@float}
    {\ifstierhere\global\stierherefalse\stiergap{\intextsep}\else\stierrestore\fi}{}{\stierpatcherror}%
  \@ifpackageloaded{longtable}{%
    \LTpre=\intextsep \LTpost=\intextsep
    \patchcmd{\LT@start}{\penalty\z@\vskip\LTpre}
      {\addpenalty\z@\stiergap{\LTpre}}{}{\stierpatcherror}}{}%
  \pretocmd{\@trivlist}{\stierdisplayedge}{}{\stierpatcherror}%
  \pretocmd{\@endparenv}{\stierdisplayedge}{}{\stierpatcherror}%
  \def\adjust@parskip@nobreak{\stierheadspace{\@topsep}}%
  \patchcmd{\endabstract}{\vspace{0.6em}}{\addvspace{0.6em}}{}{\stierpatcherror}}
\AtBeginDocument{\stiercollapse}
\newcommand{\stierproofhead}{%
  \stierdisplayedge
  \begingroup
    \belowdisplayskip=\belowdisplayshortskip
    \stierdisplayedge
  \endgroup
  \stiergap{0.45\stierpitch}}
\newcommand{\stiertablepenalty}{}
\let\stiersmallskip\smallskip
\AtBeginEnvironment{proof}{%
  \def\@nbitem{\stierheadspace{\@topsep}}%
  \def\stiertablepenalty{\addpenalty\@M}%
  \partopsep\z@skip
  \let\stierlist\trivlist
  \def\trivlist{\topsep=0.45\baselineskip\let\trivlist\stierlist\trivlist}%
  \let\stierenddisplay\]%
  \protected\def\]{\stierenddisplay\@ifnextchar\textbf{\par\stierproofhead\noindent}{}}%
  \let\stierbold\textbf
  \protected\def\textbf{%
    \ifvmode\if@inlabel\else
      \stierproofhead%
    \fi\fi\stierbold}%
  \def\smallskip{\if@inlabel\else
    \ifvmode\stierproofhead\else\stiersmallskip\fi
  \fi}}
\AfterEndEnvironment{abstract}{%
  \renewenvironment{center}{\par\stiertablepenalty\if@nobreak\stierheadspace{\intextsep}\else\stiergap{\intextsep}\fi
    \centering\ignorespaces}
    {\par\nointerlineskip\stiertablepenalty\stiergap{\intextsep}}}
\makeatother

\ifdefined\pdftexversion\else
\newwrite\unicodemap
\begingroup\catcode`\%=12 \gdef\mapheader{
\newcommand{\unicodefont}[2]{%
  \immediate\openout\unicodemap=\jobname-#1.cmap
  \immediate\write\unicodemap{\mapheader}%
  \immediate\write\unicodemap{%
  /CIDInit /ProcSet findresource begin 12 dict begin begincmap
  /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
  /CMapName /#1-UCS def /CMapType 2 def
  1 begincodespacerange <00> <FF> endcodespacerange
  #2
  endcmap CMapName currentdict /CMap defineresource pop end end}%
  \immediate\closeout\unicodemap
  \AtBeginDvi{}}
\unicodefont{txexs}{%
  100 beginbfchar
  <00> <0028> <01> <0029> <02> <005B> <03> <005D> <04> <230A> <05> <230B> <06> <2308>
  <07> <2309> <08> <007B> <09> <007D> <0A> <27E8> <0B> <27E9> <0C> <007C> <0D> <2016>
  <10> <0028> <11> <0029> <12> <0028> <13> <0029> <14> <005B> <15> <005D> <16> <230A>
  <17> <230B> <18> <2308> <19> <2309> <1A> <007B> <1B> <007D> <1C> <27E8> <1D> <27E9>
  <20> <0028> <21> <0029> <22> <005B> <23> <005D> <24> <230A> <25> <230B> <26> <2308>
  <27> <2309> <28> <007B> <29> <007D> <2A> <27E8> <2B> <27E9> <30> <239B> <31> <239E>
  <32> <23A1> <33> <23A4> <34> <23A3> <35> <23A6> <36> <23A2> <37> <23A5> <38> <23A7>
  <39> <23AB> <3A> <23A9> <3B> <23AD> <3C> <23A8> <3D> <23AC> <3E> <23AA> <3F> <007C>
  <40> <239D> <41> <23A0> <42> <239C> <43> <239F> <44> <27E8> <45> <27E9> <50> <2211>
  <51> <220F> <58> <2211> <59> <220F> <62> <02C6> <63> <02C6> <64> <02C6> <65> <02DC>
  <66> <02DC> <67> <02DC> <68> <005B> <69> <005D> <6A> <230A> <6B> <230B> <6C> <2308>
  <6D> <2309> <6E> <007B> <6F> <007D> <70> <221A> <71> <221A> <72> <221A> <73> <221A>
  <77> <2016> <80> <0028> <81> <0029> <82> <005B> <83> <005D> <84> <230A> <85> <230B>
  <86> <2308> <87> <2309> <88> <007B> <89> <007D> <8A> <27E8> <8B> <27E9> <8C> <007C>
  <8D> <2016> <9A> <02C6>
  endbfchar
  9 beginbfchar
  <9B> <02C6> <9C> <02C6> <9D> <02DC> <9E> <02DC> <9F> <02DC> <CD> <2211> <CE> <220F>
  <D5> <2211> <D6> <220F>
  endbfchar}
\unicodefont{txsys}{%
  87 beginbfchar
  <00> <2212> <01> <00B7> <02> <00D7> <03> <2217> <04> <00F7> <06> <00B1> <07> <2213> <0E> <25E6>
  <0F> <2022> <10> <224D> <11> <2261> <12> <2286> <13> <2287> <14> <2264> <15> <2265> <18> <223C>
  <19> <2248> <1A> <2282> <1B> <2283> <1C> <226A> <1D> <226B> <20> <2190> <21> <2192> <22> <2191>
  <23> <2193> <24> <2194> <2F> <221D> <30> <2032> <31> <221E> <32> <2208> <33> <220B> <37> <21A6>
  <38> <2200> <39> <2203> <3B> <2205> <3E> <22A4> <3F> <22A5> <41> <D835DC9C> <42> <212C> <43> <D835DC9E>
  <44> <D835DC9F> <45> <2130> <46> <2131> <47> <D835DCA2> <48> <210B> <49> <2110> <4A> <D835DCA5> <4B> <D835DCA6>
  <4C> <2112> <4D> <2133> <4E> <D835DCA9> <4F> <D835DCAA> <50> <D835DCAB> <51> <D835DCAC> <52> <211B> <53> <D835DCAE>
  <54> <D835DCAF> <55> <D835DCB0> <56> <D835DCB1> <57> <D835DCB2> <58> <D835DCB3> <59> <D835DCB4> <5A> <D835DCB5> <5B> <222A>
  <5C> <2229> <5E> <2227> <5F> <2228> <62> <230A> <63> <230B> <64> <2308> <65> <2309> <66> <007B>
  <67> <007D> <68> <27E8> <69> <27E9> <6A> <007C> <6B> <2225> <6E> <005C> <70> <221A> <72> <2207>
  <9C> <2205> <9D> <002F> <B8> <002B> <B9> <0028> <BA> <0029> <BB> <005B> <BC> <005D>
  endbfchar}
\unicodefont{txsyb}{%
  26 beginbfchar
  <41> <D835DD38> <42> <D835DD39> <43> <2102> <44> <D835DD3B> <45> <D835DD3C> <46> <D835DD3D> <47> <D835DD3E> <48> <210D>
  <49> <D835DD40> <4A> <D835DD41> <4B> <D835DD42> <4C> <D835DD43> <4D> <D835DD44> <4E> <2115> <4F> <D835DD46> <50> <2119>
  <51> <211A> <52> <211D> <53> <D835DD4A> <54> <D835DD4B> <55> <D835DD4C> <56> <D835DD4D> <57> <D835DD4E> <58> <D835DD4F>
  <59> <D835DD50> <5A> <2124>
  endbfchar}
\fi

\newcommand{\copyliteral}[1]{\ifdefined\pdftexversion\pdfliteral direct{#1}\else\fi}
\newcommand{\unseen}[1]{\smash{\hbox{\copyliteral{3 Tr}#1\copyliteral{0 Tr}}}}
\ExplSyntaxOn
\NewDocumentCommand{\tocopy}{mm}{
  \str_set_convert:Nnnn \l_tmpa_str {#1} {default} {utf16be/hex}
  \copyliteral{/Span<</ActualText<FEFF\l_tmpa_str>>>BDC}\rlap{\unseen{(}}#2\llap{\unseen{)}}\copyliteral{EMC}}
\ExplSyntaxOff
\newcommand{\rootof}[2]{\mathord{\tocopy{√(#2)}{\sqrt{#1}}}}
\newcommand{\half}{\mathord{\tocopy{½}{\frac12}}}
\newcommand{\quarter}{\mathord{\tocopy{¼}{\frac14}}}
\newcommand{\threequarters}{\mathord{\tocopy{¾}{\frac34}}}
\newcommand{\threeeighths}{\mathord{\tocopy{⅜}{\frac38}}}
\newcommand{\sixeighths}{\mathord{\tocopy{6/8}{\frac68}}}
\newcommand{\thalf}{\mathord{\tocopy{½}{\tfrac12}}}
\newcommand{\tthreequarters}{\mathord{\tocopy{¾}{\tfrac34}}}

\newcommand{\Title}{The cost of memory under bias}
\newcommand{\ShortTitle}{The cost of memory under bias}
\hypersetup{pdftitle={The cost of memory under bias},pdfauthor={Adam Benenson},hypertexnames=false}
\author{Adam Benenson\thanks{\raggedright\urlstyle{tt}\href{mailto:adam@adambenenson.com}{adam@adambenenson.com} \textperiodcentered{} Lean~4: \url{https://github.com/abenenson/cost-of-memory}, v1.0.1.}}
\date{January 2027}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\proofpart}[2]{\section*{#1\quad #2}\phantomsection\label{part:#1}\addcontentsline{toc}{section}{#1\space #2}}
\newsavebox{\formula}
\newcommand{\fitmath}[1]{\sbox{\formula}{\(\displaystyle #1\)}%
\ifdim\wd\formula>.92\linewidth
\typeout{FITTED \the\wd\formula\space at line \the\inputlineno}%
\resizebox{.92\linewidth}{!}{\usebox{\formula}}\else\usebox{\formula}\fi}
\setlength{\emergencystretch}{4em}
\newcommand{\supp}[1]{\csname supp@#1\endcsname}
\makeatletter
\@namedef{supp@th:contrast}{11}
\@namedef{supp@th:price}{12}
\@namedef{supp@th:time}{13}
\@namedef{supp@th:free}{14}
\@namedef{supp@th:visible}{63}
\@namedef{supp@prop:near-reversible}{69}
\@namedef{supp@prop:sharp-rate}{70}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Below its critical temperature an Ising ferromagnet has two phases and can hold a bit. At equilibrium a nonzero uniform field leaves one. Bennett and Grinstein explained how irreversible local rules can keep both. What does this cost in spin-flip entropy production? Take a rule on \(\mathbb Z^D\), \(D\ge2\), of fixed range and rate bounds, with two stationary states a fixed distance apart in mean spin at every constant field up to \(w\). The natural guess is \(w^2\), and such a rule pays at least that order if its spins only follow their neighbors. But the cost can be exponentially small, though never zero. A surface sets the scale: in regions of side \(1/w\), field and boundary balance. Every state of the rule, stationary or not, costs at least \(c\exp(-C/w^{D-1})\) per spin on large centered cubes. For each positive \(\alpha<D-1\), suitable constants and small \(w\), we design a site-dependent rule with two such states under all static fields up to \(w\), costing at most \(C'\exp(-c'/w^\alpha)\). In the plane, for suitable constants, the least cost is \(\exp[-\Theta(1/w)]\). Our designs need a tiny drive: an exponentially close undriven rule has one stationary state under each such field. Cheap states are near equilibrium: a typical block, given the rest of the cube, nearly follows the Gibbs law of one local energy, fixed by rule and field. All theorems are proved in Lean~4.
\end{abstract}

\section{Introduction}
At equilibrium a weak field decides what a magnet remembers. Below its critical temperature an Ising model has two phases. In a field, however weak, droplets of the favored phase form and grow, and one phase is left. In 1985 Bennett and Grinstein \cite[pp.~657--658]{bg} explained why an irreversible rule can escape this. Their example is a voting rule of Toom. All spins are updated at once, and each follows the majority of itself and its northern and eastern neighbors. Toom proved that for small noise this rule keeps two stable phases (\cite{toom}, as quoted in \cite{bg}; for a review see \cite{grin}). The noise may even favor one of them, which acts like a field. So irreversibility can protect a bit from a field. How much irreversibility does it take?

\looseness=-1 We measure it by entropy production. The system is the infinite grid \(\mathbb Z^D\) of Ising spins, \(D\ge2\). Each spin flips alone, at a rate set by the spins within a fixed distance, and every rate lies between two fixed positive numbers. So no flip is perfectly reliable and no spin is ever safe. The size \(w\) is given, and the rule may be built for it. Then a static field, or bias, of size at most \(w\) acts on every spin, a weak push that helps one answer and hinders the other. The bit is kept if under the same field the rule still has two stationary states, with mean spins a fixed amount apart. How small can the entropy production per spin be? Almost zero, but never zero: it can be exponentially small in a power of \(1/w\), and a surface limits the power.

The natural guess is \(w^2\). A drive of size \(w\) sustains currents of size \(w\), and dissipation is their product. A large class of memories cannot beat it. Call a rule \emph{attractive} if every spin only follows its neighbors: turning some of them to plus never makes it less inclined to be plus. We prove that, at fixed range and rate bounds, an attractive rule that keeps the bit pays at least order \(w^2\) per spin. Toom's rule is attractive. Run in continuous time and quick enough to follow the majority, it keeps the bit in every constant field of size at most \(1\), and it pays at least a fixed amount per spin. We do not know an attractive rule that reaches the order \(w^2\). A much cheaper memory needs spins that work against their neighbors, by an amount of at least order \(w\) per spin on average.

In general the guess is wrong. Once spins may work against their neighbors, the cost can fall below every power of \(w\). We find how far. In dimension \(D\) every rule that keeps the bit pays at least \(c\exp(-C/w^{D-1})\) per spin on large centered cubes. For every \(\alpha<D-1\) one can fix a range, limits on the rates and a gap such that, at each small \(w\), some rule within them pays at most \(C\exp(-c/w^\alpha)\). In two dimensions, for suitable choices of the three, the infimum of the cost is \(\exp[-\Theta(1/w)]\).

The lower bound holds at every static field of size at most \(1\), field zero included: a rule that can resist a field pays even when there is none. The upper bound holds, in the two stationary states, at every static field of size at most \(w\).

The low price has its limits. Our rules are finely tuned: for each of them there is an undriven rule, with rates that differ by a relative amount of at most \(C\exp(-c/w^\alpha)\), that has only one stationary state, whatever the static field. And we prove the low price for one demand only, two states against static fields. Table~\ref{tab:prices} sets it beside three other demands.

\begin{table}[t]
\centering\small
\caption{What a rule pays per spin and unit of time on large centered cubes, in order of magnitude. The range, the limits on the rates and the gap between two states are fixed, and \(w\le1\).}\label{tab:prices}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.38\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}@{}}
\toprule
What is asked of the rule & Every rule pays at least & What is known from above\\
\midrule
Two states under each constant field of size at most \(w\) & \(\exp(-C/w^{D-1})\) \newline (Theorem~\ref{th:grid}) & \(\exp(-c/w^\alpha)\) for each positive \(\alpha<D-1\), and \(\alpha=1\) in the plane, even against all static fields of size at most \(w\)\\
\addlinespace
The same, and the rule is attractive & \(w^2\) (Theorem~\ref{th:attractive}) & no rule known at this order\\
\addlinespace
Nothing, but a uniform field switches between \(w\) and \(-w\) after every \(T\ge1\) units of time & \(w^2/T\) on average \newline (Proposition~\ref{prop:switch}) & open if the bit must be kept (Problem~\ref{pr:switch})\\
\addlinespace
Two states without a field, after every change of the rates by factors between \(1\) and \(e^r\), \(0<r\le1\), in a rule that repeats itself after \(\ell\) sites & \(r^2/\ell^D\) \newline (Proposition~\ref{prop:errors}) & Toom's rule meets the demand for \(r=1\)\\
\bottomrule
\end{tabular}
\end{table}

Resisting a weak field can be almost free, but it is never free. What sets the price is a surface. In a region of side \(\ell\) the field gains \(w\ell^D\) and the boundary resists with \(\ell^{D-1}\) (Figure~\ref{fig:surface}). Beyond \(\ell=1/w\) the field wins unless the rule is driven. At that length the surface is \(w^{-(D-1)}\). It enters through its exponential for the following reason. To show that the rule is out of equilibrium, we compare it with an equilibrium law, box by box, and to refresh a box by single flips one may have to cross states whose probability is smaller by a factor exponential in the surface of the box. The cost per spin cannot fall below \(c\exp(-C\cdot\text{surface})\), and our rules come as close to that as we like in the exponent. In two dimensions they reach it.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.9]
\foreach \x in {0,...,8}{\foreach \y in {0,...,6}{
  \pgfmathtruncatemacro{\inside}{and(and(\x>1,\x<7),and(\y>0,\y<6))}
  \ifnum\inside=1\relax\node[font=\footnotesize,inner sep=0pt,text=warm] at (.48*\x,.48*\y) {$\boldsymbol{+}$};
  \else\node[font=\footnotesize,inner sep=0pt,text=slate] at (.48*\x,.48*\y) {$\boldsymbol{-}$};\fi}}
\draw[ink,line width=.9pt] (.72,.24) rectangle (3.12,2.64);
\draw[slate,{Stealth[length=3.5pt]}-{Stealth[length=3.5pt]}] (.72,-.4) -- node[below,font=\small,text=ink] {$\ell$} (3.12,-.4);
\begin{scope}[shift={(6.3,-.1)}]
\draw[slate,-{Stealth[length=4pt]}] (0,0) -- (5,0) node[right,font=\small,text=ink] {$\ell$};
\draw[slate,-{Stealth[length=4pt]}] (0,0) -- (0,3.3);
\draw[ink,line width=1pt] (0,0) -- (4.5,2.25);
\draw[warm,line width=1pt,domain=0:4.4,samples=60] plot (\x,{.1667*\x*\x});
\node[font=\small,anchor=west] at (4.55,2.2) {the boundary resists: $\ell$};
\node[font=\small,anchor=west,text=warm] at (4.5,3.15) {the field gains: $w\ell^2$};
\draw[slate,densely dashed] (3,1.5) -- (3,0) node[below,font=\small,text=ink] {$1/w$};
\fill[ink] (3,1.5) circle (1.6pt);
\end{scope}
\end{tikzpicture}
\caption{The surface argument, drawn in the plane and without constants. A field towards plus gains \(w\ell^2\) when a region of side \(\ell\) turns, and the boundary of the region resists with \(\ell\). The two meet at \(\ell=1/w\), where the boundary is \(1/w\).}
\label{fig:surface}
\end{figure}

How can so small a drive win? Our rule is cheap because its irreversible step is weak, and it works because the step is repeated. The grid is cut into cells. Each cell keeps its sign in a small magnet and votes with two other cells on its next sign. A long counter stands between the vote and the sign. Its length is set by a number \(k\). At each tick of the counter a tiny drive pushes it towards the result of the vote. The sign follows only when the counter has gained many times \(2^k\) ticks. Over each \(2^k\) of them the small pushes add up to a strong one. So a drive of size about \(2^{-k}\) is enough. Its effect is linear in the drive and accumulates. Its cost per unit of time is quadratic, at most about \(4^{-k}\), and does not. For example, in a single counter with \(k=20\) the rates of a tick forward and back differ by two parts in \(100\,000\). If its input is held fixed, the output is wrong with probability below \(5\) in \(100\,000\), and at any constant rate of input flips the stationary cost is below \(10^{-9}\) per unit of time. The small steps take time: the signs that store the counter flip only rarely (Section~\ref{sec:design}). We can take \(k\) of order \(w^{-\alpha}\) for any positive \(\alpha\) below \(D-1\), and \(k\) of order \(1/w\) in two dimensions. Section~\ref{sec:design} explains the rule.

\looseness=-1 The rule differs from site to site. We do not know whether a rule that is the same at every site can do as well.

What does the price measure? For a finite Markov chain in a stationary state, seen in full, entropy production is the rate at which a film of the chain can be told from the film run backwards \cite{mn}. On the grid we define the price by the flows between the words that an observer sees in a large cube. In a stationary state a machine with these dynamics that obeys local detailed balance dissipates at least this much. For a state that still changes, we count the total entropy production of these observed flows. It contains the change in the entropy of the cube and is not the heat given to the surroundings alone \cite{seifert}. Our lower bound concerns this total. The spins that count and check are part of the system: they are noisy, they feel the field, and they are charged like all others. There is no outside controller. What stays unpriced is a second cause for the same flip: a machine in which several causes with different odds drive one flip can dissipate more than we count.

\paragraph{What is proved where.}
The paper has three theorems, all on the infinite grid: the price of the bit (Theorem~\ref{th:grid}), laws of small cost (Theorem~\ref{th:near}) and attractive rules (Theorem~\ref{th:attractive}). Theorem~\ref{th:grid} is the main one. Its lower bound is proved in full in Section~\ref{sec:proof}. It holds for every state of the rule, stationary or not, and uses the two stationary states only at finitely many constant fields. Section~\ref{sec:design} explains the designs. They resist every static field of size at most \(w\), even one that varies from spin to spin. So \(D-1\) is the supremum of the exponents. For \(D=2\) it is attained. For \(D\ge3\) we do not know. Proposition~\ref{prop:drive} says that the designs need their drive, and Proposition~\ref{prop:switch} what every rule pays when the field changes in time.

By Theorem~\ref{th:near} a small cost means nearly equilibrium, block by block. The rule and its field fix one local energy. In a state of small cost a typical block of fixed size, given the other spins of a large cube, nearly follows the Gibbs law of that energy. Two cheap states can still differ as a whole, because one energy can have several Gibbs states. Theorem~\ref{th:attractive} is the bound \(w^2\) for attractive rules, with a correction for rules that are only nearly attractive. It assumes the same two laws as the lower bound in Theorem~\ref{th:grid}, and Section~\ref{sec:attractive} proves it in full. Proposition~\ref{prop:errors} is the bound for rules that tolerate errors.

The supplement has the complete written proofs of Theorem~\ref{th:near} and of the designs. It also has five further theorems, four on finite cubes and one on the grid, which Section~\ref{sec:finite} describes. All theorems are also proved in Lean, and Section~\ref{sec:methods} says where.

The distance over which spins interact and the limits on their rates stay fixed as \(w\) goes to \(0\). Only the pattern of the rule changes, in cells whose side grows like a power of \(1/w\). The designs know the size of the field and not the field. Size goes to infinity first, at fixed \(w\). The constants are fixed, not optimized, and far from physical values: the magnets for \(\alpha<D-1\) have inverse temperatures from 40 to 320.

\subsection{Related work}\label{sec:related}
\paragraph{Memory and irreversibility.}
Toom's stability theorem has a version in continuous time, due to Gray \cite{gray}. Swart, Szab\'o and Toninelli \cite{sst} give a recent account of such proofs. Lebowitz, Maes and Speer \cite{lms} relate noisy synchronous rules to space-time Gibbs measures. Two phases over an open range of parameters also occur in models of moving interfaces \cite{munoz}. We treat \(D\ge2\), where a surface can grow with the region that it bounds. One dimension is a different matter: attractive or repulsive nearest-neighbor rules with positive periodic rates have only one stationary law there \cite{grayline}, but G\'acs \cite{gacs} constructed automata that keep information under noise, in discrete and in continuous time.

Bennett and Grinstein also state, without a derivation, a nucleation rate of order \(\exp(-\mathrm{const}/s^{D-1})\) at a distance \(s\) outside the region with two stable phases \cite[p.~660]{bg}. For Ising dynamics at low temperature in every dimension \(D\ge2\), Schonmann \cite{sch} proved that the unfavored phase lasts for a time of order \(\exp(\mathrm{const}/h^{D-1})\) in a weak uniform field \(h\), with different constants in the two bounds. Schonmann and Shlosman \cite{ss} obtained the sharp weak-field relaxation scale for planar kinetic Ising models. Our question concerns a different quantity with the same exponent: the entropy production needed to prevent the loss of the unfavored answer. Stahl, Lake and Khemani \cite{slk} ask about the entropy needed to protect information for a given time. In their simulations of a planar two-temperature Ising rule, a finite droplet of the favored phase shrinks as long as the field is below a critical size, which for small temperature differences looks about linear in the difference at the sizes simulated. Our construction gives no estimate of this critical field. Crochik and Tom\'e \cite{ct} computed the entropy production per site of the majority-vote model in a mean-field approximation and by simulation. A recent manuscript \cite{mlc}, whose proofs we have not checked, derives the low-temperature entropy production per site of a lattice of driven double-well oscillators that keeps its sign under forces up to a fixed size. It is exponentially small in the inverse temperature. There the noise goes to zero, while here the rates stay between fixed bounds. Horowitz, Zhou and England \cite{hze} bound from below the dissipation needed to hold a Markov jump process in a prescribed distribution, with undriven rates that are fixed and satisfy detailed balance. Here no distribution is prescribed, and we choose the whole local rule. Goel \cite{goel} studies an entropy cost of order for continuous symmetry without a prescribed field window.

\paragraph{Memory near equilibrium.}
Several recent preprints of Douglas and Mghirbi are close to parts of this work. We rely on none of their results, and we have not checked their proofs in full. We use two ideas from \cite{dm}, named in Sections~\ref{sec:grid} and~\ref{sec:errors}.

The nearest to our lower bound is \cite[Theorem~B(i)]{dmc}. There an energy of bounded range and strength is given, with a bath of single-site changes, at rates bounded below, that leaves its Gibbs law unchanged, and every law with excess free energy \(x\) per site loses free energy at a rate of at least \(a\exp(-C/x^{D-1})\) per site. One case of our lower bound is a short step from it (end of Section~\ref{sec:proof}). Theorem~\ref{th:grid} is the case where no Gibbs law is given.

Two others show that memory can sit close to equilibrium if the range may grow. In dimension at least two, every open set of noisy synchronous rules of unrestricted range contains an open set of rules with two translation-invariant stationary laws \cite[Theorem~A]{dmr}. At fault rate \(p\) near \(1/2\), about \((1-2p)^{-2}\) inputs per site are needed, and suffice, to keep either of two constant starts right with probability at least \(1/2+(1-2p)/4\) at every site and time \cite[Corollary~3.9]{dmf}. Neither paper computes an entropy production. In our problem the range is fixed while \(w\) goes to \(0\).

\paragraph{What this paper adds.}
The lower bound starts from a table of flip rates. No Gibbs law is given and none is known to be stationary. The energy is read off the rule. All causes of a flip are merged into one flow, so the price is no greater than a sum over channels, and a lower bound for it holds for that sum too. Every law of the rule pays, and not only the two stationary laws that hold the gap. The designs hold two stationary laws against a field of either sign at a fixed range. They show that the surface exponent in the lower bound cannot be lowered.

\section{The main theorem}\label{sec:grid}
From here on a rule is given by its table of rates, a state is a law, that is, a probability law on the configurations, and price means cost. Let \(D\ge2\) and put \(d=D-1\). A \emph{table} gives a rate \(c_i(x)\in[1,1+K]\) for each site \(i\in\mathbb Z^D\) and each configuration \(x\) of spins \(x_i\in\{-1,1\}\). It reads only the sites within sup distance \(R\) of \(i\), its own included, and may depend on the site. A \emph{field} is a bounded vector \((h_i)\), fixed in time. Under it the spin \(x_i\) flips, alone, at rate
\[
 d_i(x)=c_i(x)e^{-h_ix_i}.
\]
These rates define one Markov evolution on the whole grid \cite[Chapter~I]{liggett} (Supplement, Part~I). A law is \emph{invariant}, or stationary, if the evolution preserves it.

\paragraph{The cost.}\looseness=-1 For numbers \(u,v\ge0\) put \(\Phi(u,v)=(u-v)\log(u/v)\). Two zeros contribute zero, a single zero contributes infinity. Logs are natural. Let \(Q_m\) be the centered cube of side \(2m+1\). For any law \(\nu\), any finite set \(Q\) of sites, a word \(z\) of spins on \(Q\) and \(i\in Q\), let \(u_i(z)\) be the integral of \(d_i\) over the event that the spins on \(Q\) are \(z\). This is the flow out of \(z\) by flips at \(i\) that an observer of \(Q\) sees. Let \(z^i\) be \(z\) with the spin at \(i\) flipped, and put
\[
 P_Q(\nu)=\sum_{i\in Q}\ \sum_{\{z,z^i\}}\Phi\bigl(u_i(z),u_i(z^i)\bigr).
\]
\looseness=-1 Every site of \(Q\) counts. An observer who also sees spins outside \(Q\) finds at least as much at the same sites, by the log-sum inequality. For a law that is not stationary, \(P_Q\) is the total entropy production of these flows at one instant, and it contains the change in the entropy of the spins. The log-sum inequality also shows that splitting a flip into several mechanisms can only raise the cost (for merged states see \cite{esposito}). So the lower bound survives every such refinement, while our small upper bounds concern the merged price. They need not bound heat currents between reservoirs whose transitions cannot be told apart in the spins.

\paragraph{The gap.} For two laws \(\mu^+,\mu^-\) the \emph{gap} is the lower limit, as \(m\) grows, of \(|Q_m|^{-1}\sum_{i\in Q_m}(\mu^+x_i-\mu^-x_i)\). Here \(\mu F\) denotes the mean of \(F\). With a positive gap, one spin chosen at random in a large cube already tells the label better than a fair guess.

\begin{theorem}[The infinite grid]\label{th:grid}
Let \(D\ge2\) and \(d=D-1\).
\begin{enumerate}
\item Fix \(K\ge0\), an integer \(R\ge1\) and \(0<\delta\le2\). There are \(c,C>0\) such that the following holds for every \(0<w\le1\) and every table on \(\mathbb Z^D\) with these \(K\) and \(R\). Suppose that at each of \(\lceil8/\delta\rceil\) equally spaced constant fields in \([-w,w]\), ends included, the evolution has two invariant laws with gap at least \(\delta\). Then there is \(m_1\) such that for every \(m\ge m_1\), every field with \(|h_i|\le1\) and \textbf{every} law \(\nu\), invariant or not,
\[
 P_{Q_m}(\nu)\ \ge\ c\,e^{-C/w^{d}}\,|Q_m| .
\]
\item Fix \(0<\alpha<d\). There are fixed \(K,R,\delta,c,C,w_0>0\) such that for every \(0<w\le w_0\) one table on \(\mathbb Z^D\) has, under every field with \(|h_i|\le w\), two invariant laws with gap at least \(\delta\), and for each of them
\[
 \limsup_{m\to\infty}P_{Q_m}(\mu^\pm)/|Q_m|\ \le\ C\,e^{-c/w^{\alpha}} .
\]
\item Let \(D=2\). The exponent \(1\) is attained. There are fixed \(K,R,\delta,a,b,w_0>0\) such that the following holds for every \(0<w\le w_0\). Some table on \(\mathbb Z^2\) with these \(K\) and \(R\) has, under every field with \(|h_i|\le w\), two invariant laws with gap at least \(\delta\), and \(\limsup_mP_{Q_m}(\mu^\pm)/|Q_m|\le e^{-a/w}\). For every table with these \(K\) and \(R\) that has two invariant laws with gap at least \(\delta\) at each constant field in \([-w,w]\) there is \(m_1\) such that \(P_{Q_m}(\nu)\ge e^{-b/w}|Q_m|\) for every \(m\ge m_1\), every field with \(|h_i|\le1\) and every law \(\nu\).
\end{enumerate}
\end{theorem}

In part 1 the constants depend on \(D,K,R,\delta\) only. The size \(m_1\) depends on the table, on \(w\) and on \(\delta\), and not on the field at which the price is read or on \(\nu\). In part 2 the table is fixed before the field, and the constants depend on \(D\) and \(\alpha\). Part 1 excludes every exponent above \(d\) and part 2 gives every exponent below it. So \(d\) is the supremum of the exponents on the grid, in every dimension. By part 3 it is attained for \(D=2\). The second half of part 3 follows from part 1, and the first half is a design.

The bounds in part 2 and in the first half of part 3 are for an observer who sees \(Q_m\) and nothing else. Whoever sees \(Q_{2m}\) can find a higher cost at the sites of \(Q_m\), but never more than \(P_{Q_{2m}}(\mu^\pm)\). Per site of \(Q_m\) and for large \(m\) this is at most about \(2^D\) times the stated bound. For a fixed set of sites and a window that grows without limit we give no such bound.

Part 1 says more than a bound on the two invariant laws. If some law of the rule, at some field of size at most one, costs less than the bound on infinitely many cubes, then the rule cannot keep the bit against all constant fields in \([-w,w]\).

\paragraph{Tolerance to fields only.} The designs survive static fields, but not every small change of the rule.

\begin{proposition}[Two laws need the drive]\label{prop:drive}
The constants and the tables in Theorem~\ref{th:grid}, parts 2 and 3, can be chosen with the following property. There is \(K_0>0\), fixed before \(w\) like the other constants, and for each of these tables \((c_i)\) there is a second table \((c^0_i)\) with the same range \(R\) and with rates in \([1,1+K_0]\) such that
\begin{enumerate}
\item \(|\log c_i-\log c^0_i|\le C\,e^{-c/w^{\alpha}}\) at every site and configuration, and at most \(e^{-a/w}\) in part 3;
\item under \textbf{every} field, whatever its size, the second table has exactly one invariant law \(\mu\), and \(P_{Q_m}(\mu)=0\) for every \(m\).
\end{enumerate}
\end{proposition}

The second table is the design without its drive, up to one common factor in all rates. Without the drive the cells no longer hear each other. Each finite piece evolves by itself and is reversible, so it has one law, and this law costs nothing (Supplement, Parts~I and~G). So in these designs an exponentially small drive is the difference between one stationary law and two. We prove this for our designs, and not for every cheap rule.

In a cheap rule that repeats itself after few sites some tuning is forced. Let a table repeat itself after \(\ell\) sites in every direction, and let some law, at some field of size at most \(1\), cost \(\varepsilon\) per site on a large cube. Then for every gap \(\delta>0\) and every \(r\le1\) above a constant times \((\varepsilon\ell^D)^{1/2}\), some change of the rates by factors between \(1\) and \(e^r\) gives a table that does not have two invariant laws with gap at least \(\delta\) without a field (Proposition~\ref{prop:errors}). In other words, a rule which survives every small change must pay much more, if it is the same at every site or repeats itself after few sites. This is why there is no conflict with Douglas and Mghirbi \cite[Proposition~2.8]{dm}, who ask a memory to work for \emph{every} rule near the given one. Around our designs, that test contains the second table, and our test does not. For the planar design with the exponent 1 (Supplement, Part~P) we use their idea of carrying long interactions in the plane by strips of logarithmic width.

\paragraph{What a changing field costs.} Now let the field change in time, on one table. Let \(h_i(t)\) be the field at site \(i\) at time \(t\). We take fields that are constant on each of finitely many intervals of time. The law \(\nu_t\) at time \(t\) moves with the evolution of the field that is on, and it does not jump when the field does. Every initial law has such laws. While the field is constant, the evolution \(P_t\) is linear and positive with \(P_t1=1\). So \(f\mapsto\int P_tf\,d\nu_0\) is the integral of \(f\) against a law on the compact space of all configurations, by the Riesz representation theorem. At each change of the field one starts again from the law reached. The movement of the field at \(i\) within one unit of time is measured by
\[
 \operatorname{osc}_i=\int_0^1\!\!\int_0^1|h_i(t)-h_i(s)|\,ds\,dt .
\]
Let \(Q_m^\circ\) be the set of sites of \(Q_m\) for which all sites within distance \(R\) lie in \(Q_m\).

\begin{proposition}[A changing field]\label{prop:switch}
Let \(D\ge2\), \(K\ge0\) and let \(R\ge1\) be an integer. There are \(c>0\) and \(m_1\) such that the following holds for every table on \(\mathbb Z^D\) with these \(K\) and \(R\) and every initial law.
\begin{enumerate}
\item Let the field be constant on each of finitely many intervals that make up \([0,1]\), with \(|h_i(t)|\le1\). Then for every \(m\)
\[
 \int_0^1P_{Q_m}(\nu_t)\,dt\ \ge\ c\sum_{i\in Q_m^\circ}\operatorname{osc}_i^2 .
\]
\item Let \(|h|\le1\), let the field be \(h\) at every site at first, and let it change its sign after every \(T\ge1\) units of time. Then \(\int_0^{2kT}P_{Q_m}(\nu_t)\,dt\ge c\,k\,h^2|Q_m|\) for every integer \(k\ge1\) and every \(m\ge m_1\).
\end{enumerate}
\end{proposition}

No memory is assumed. Every rule in the class pays this, whether it keeps a bit or not. A field that switches between \(w\) and \(-w\) every \(T\ge1\) units of time costs on average, over whole cycles, at least \(cw^2/(2T)\) per site and unit of time. A slow change is no way out. Let a uniform field of size at most \(1\) move from \(-w\) to \(w\) in time \(T\ge1\), in steps that stay within \(w/(6T)\) of a motion at constant speed. Then \(\operatorname{osc}_i\ge w/(3T)\) in each full unit of time, and the field costs at least order \(w^2/T\) per site in total on large cubes. By part 1, if a large cube costs at most \(C\exp(-c/w^\alpha)\) per site within a unit of time, then the mean of \(\operatorname{osc}_i^2\) over \(Q_m^\circ\) is at most of this order too. Our designs can have their price only while the field moves this little. For a given rule the cost can be far larger. For the heat-bath Ising magnet below its critical temperature, in a field that sweeps slowly between two fixed opposite values, a preprint of Douglas and Mghirbi shows that the work lost in each cycle falls only like a power of the logarithm of the speed \cite{dmh}. Section~\ref{sec:switch} proves the proposition.

\section{Proof of the lower bound}\label{sec:proof}
The proof has four steps. A rule whose rates do not fit together around small squares makes \emph{every} law pay (Lemma~\ref{lem:everylaw}). If they nearly fit, one local energy describes the rule on a cube (Lemma~\ref{lem:cubeenergy}). Under that energy a box of side about \(1/w\) can be refreshed at a cost exponential in its surface only (Lemma~\ref{lem:box}). Under one energy the mean spin of a box is, up to the influence of its surface, the slope of a convex function of the field. Over all fields this slope rises by at most \(2\) per spin, so it cannot make a step of order \(\delta\) at each of \(\lceil8/\delta\rceil\) fields. At some field one energy therefore cannot hold two laws far apart, so the errors of the energy must do it, and they are paid for (Lemma~\ref{lem:window}). Put
\[
 m_0=(2R+1)^D-1,\quad A=2^{m_0},\quad L=\log(1+K),\quad H=AL/2 .
\]
\emph{Neighbors} are distinct sites within sup distance \(R\). \(Q\) is a cube with \(n\) sites, \(\partial Q\) is the set of sites of \(Q\) within distance \(R\) of a site outside \(Q\), and \(Q^\circ=Q\setminus\partial Q\). If \(|h_i|\le1\), all rates lie in \([e^{-1},\rho]\) with \(\rho=(1+K)e\). Constants \(C_1,C_2\) depend on \(D,K,R\) only.

\subsection{Two facts about flows}
For \(u,v>0\)
\begin{equation}\label{eq:flow}
 \tocopy{Φ(u,v) ≥ max{4·(√(u) − √(v))², √(uv)·log²(u/v)}.}{\Phi(u,v)\ge\max\Big\{4\big(\sqrt{u}-\sqrt{v}\big)^2,\ \sqrt{uv}\,\log^2(u/v)\Big\}.}
\end{equation}
The first bound is Cauchy's inequality for the integral of \(1/\rootof{x}{x}\) from \(v\) to \(u\). The second is \(t\sinh t\ge t^2\) at \(t=\half\log(u/v)\).

Let \(q\) be a positive law on the words on \(Q\). Let \(u=q(z)\bar d_i(z)\) and \(v=q(z^i)\bar d_i(z^i)\) be flows that balance at every word. Let \(\pi\) be any positive reference law, and let \(e_{z,i}\) be the log ratio of the two rates \(\bar d_i(z),\bar d_i(z^i)\) minus \(\log(\pi(z^i)/\pi(z))\). Then \(\log(u/v)-e_{z,i}\) is a difference of \(\log(q/\pi)\) between the two words, and by balance it sums to zero against the currents \(u-v\). Since \((u-v)^2\le\half(u+v)\Phi(u,v)\), which is \(|\tanh t|\le|t|\), Cauchy's inequality gives
\begin{equation}\label{eq:reference}
 P=\sum(u-v)\,e_{z,i}\le\thalf\sum(u+v)\,e_{z,i}^2 .
\end{equation}
The sums run over the unordered pairs \(\{z,z^i\}\), and \(P\) is the sum of \(\Phi(u,v)\).

\subsection{Every law pays for the circulations}
Write \(\log c_i=g_i-x_ia_i\) with \(g_i,a_i\) independent of \(x_i\), so \(|a_i|\le L/2\). Let \(\Delta_jf\) be half the difference of \(f\) at \(x_j=+,-\). For neighbors put
\[
 \kappa_{ij}=4\|\Delta_ja_i-\Delta_ia_j\|_\infty\le4L .
\]
This is the largest absolute log circulation of the rates around a square of four flips at \(i\) and \(j\). It vanishes if the rates come from an energy. A field adds a constant to the log odds at each site, so \(\kappa_{ij}\) is the same at every field. It involves no law. Let \(\mathcal K_Q\) be the sum of \(\kappa_{ij}^2\) over ordered pairs of neighbors in \(Q^\circ\).

For a law \(\nu\) let \(q\) be its marginal on \(Q\), \(P_i\) the part of \(P_Q(\nu)\) from flips at \(i\), and \(\bar d_i(z)=u_i(z)/q(z)\) the observed rate at words with \(q(z)>0\). For \(i\in Q^\circ\) it is \(d_i(z)\) itself. For \(i\in\partial Q\) it is a conditional mean, of the form \(\bar c_i(z)e^{-h_iz_i}\) with \(\bar c_i\in[1,1+K]\).

\begin{lemma}[every law pays for the circulations]\label{lem:everylaw}
\(\mathcal K_Q\le C_1P_Q(\nu)\) for every cube \(Q\), every field with \(|h_i|\le1\) and every law \(\nu\).
\end{lemma}
\begin{proof}
If \(P_Q(\nu)=\infty\) there is nothing to prove. Otherwise two opposite flows are both positive or both zero. Let \(i,j\in Q^\circ\) be neighbors and let \(W\subset Q\) be the union of the two sets they read, with \(s\) sites. Let \(p\) be the marginal on \(W\). For \(k\in W\) the flow at \(k\) merged to \(W\) lies between \(p(\zeta)/e\) and \(\rho\,p(\zeta)\) at each word \(\zeta\), even if \(k\) reads outside \(W\). Merging does not increase the price. By the first bound in \eqref{eq:flow} the square roots of two opposite merged flows at \(k\) differ by at most \(\half\rootof{P_k}{P_k}\). Hence
\[
 \rootof{p(\zeta^k)}{p(ζ^k)}\ge\rootof{p(\zeta)/(e\rho)}{p(ζ)/(eρ)}-\thalf\rootof{P_k/\rho}{P_k/ρ} .
\]
Start at a word of probability at least \(2^{-s}\) and use at most \(s\) flips. If \(S_W=\sum_{k\in W}P_k\) is below a threshold \(\theta_0>0\) that depends on \(D,K,R\), then \(p\ge f_0:=\quarter(2e\rho)^{-s}\) everywhere. The rates at \(i\) and \(j\) read only \(W\), so their merged flows are \(p\,d_i\) and \(p\,d_j\), all at least \(f_0/e\). Around the square that attains \(\kappa_{ij}\) the terms \(\log p\) cancel. Hence \(\kappa_{ij}\) is at most the sum of \(|\log(u_e/v_e)|\) over its four edges, and the second bound in \eqref{eq:flow} gives \(\kappa_{ij}^2\le4e(P_i+P_j)/f_0\). If \(S_W\ge\theta_0\), then \(\kappa_{ij}^2\le16L^2\le(16L^2/\theta_0)S_W\). Each site lies in boundedly many sets \(W\). Sum over the pairs.
\end{proof}

\subsection{One energy for a cube}
\begin{lemma}[one energy for a cube]\label{lem:cubeenergy}
For every cube \(Q\) there are an energy \(V=\sum_UJ_U\prod_{j\in U}x_j\) on \(Q\) and numbers \(E_i\ge0\), \(i\in Q\), which depend on the table and \(Q\) only, such that
\begin{enumerate}
\item \(J_U\ne0\) only if \(U\) has diameter at most \(R\), and \(\sum_{U\ni i}|J_U|\le H\) for each \(i\);
\item for every field, every law \(\nu\) with full support on \(Q\) and every flip at \(i\), the log ratio of the two observed rates differs by at most \(2E_i\) from the log ratio of the two rates of a reversible chain for \(\exp(V+\sum_ih_ix_i)\);
\item \(\Sigma_Q:=\sum_iE_i^2\le(A^2/16)\mathcal K_Q+C_2|\partial Q|\).
\end{enumerate}
\end{lemma}
\begin{proof}
For \(i\in\partial Q\) set the exterior spins in \(a_i\) to plus, and call the result \(a_i^0\). For \(i\in Q^\circ\) put \(a_i^0=a_i\). Let \(\kappa^0\) be computed from the functions \(a^0\). Expand each \(a_i^0\) in products of distinct spins. For a nonempty \(U\subset Q\) compare the coefficients of \(\prod_{j\in U\setminus\{i\}}x_j\) in \(a_i^0\), for \(i\in U\). Let \(J_U\) be their average if all are nonzero, and zero otherwise.

If the coefficient at \(i\) is nonzero, then \(U\) lies within distance \(R\) of \(i\). So \(J_U\ne0\) gives the diameter, and at most \(A\) sets count at each site. Each coefficient is at most \(L/2\) in absolute value. This proves part 1. The coefficients at \(i\) and \(j\) differ by at most \(\kappa^0_{ij}/4\), since their difference is a coefficient of \(\Delta_ja^0_i-\Delta_ia^0_j\). If the coefficient at \(i\) is nonzero and another one vanishes, the same bound holds for the coefficient at \(i\) itself. So in all cases \(J_U\) differs from the coefficient at \(i\) by at most \(\max_j\kappa^0_{ij}/4\). Hence the coefficient \(a_i^*\) of \(x_i\) in \(V\) satisfies \(|a_i^*-a_i^0|\le(A/4)\max_j\kappa^0_{ij}\).

The log ratio of the rates at \(i\in Q^\circ\) is \(-2x_i(a_i+h_i)\), and that of the reversible chain is \(-2x_i(a_i^*+h_i)\). If \(i\) and all its neighbors lie in \(Q^\circ\), take \(E_i=(A/4)\max_j\kappa_{ij}\). For the at most \(m_0|\partial Q|\) other sites of \(Q^\circ\) take \(E_i=AL\). For \(i\in\partial Q\) the log odds of \(\bar c_i\) are at most \(L\) in absolute value and \(|2a_i^*|\le2H\), so \(E_i=L/2+H\) serves.
\end{proof}

\paragraph{What was known about this step.}
The cancellation of the log masses around a cycle, at any distribution, is in Schnakenberg \cite[Eqs.~(8.21)--(8.24)]{schn}. For a single law the bound on the circulations follows from the cycle decomposition of entropy production that Yoshimura, Kolchinsky, Dechant and Ito \cite[Eqs.~(42)--(45)]{ykdi} prove at an arbitrary distribution, extending his steady-state decomposition \cite[Eq.~(9.8)]{schn}. Here the constant depends neither on the law nor on the size of the cube. At price zero the conclusion is known. Maes, Redig and Verschuere \cite[Main Theorem and Corollary~1]{mrv} take translation-invariant rates of finite range and a translation-invariant stationary law whose density under a local change is bounded below. If its entropy production is zero, it is a reversible Gibbs state, in every dimension. Douglas and Mghirbi prove a counterpart for translation-invariant synchronous rules on a torus whose one-site probabilities are bounded below. From every initial law, each step after the first produces at least a constant times the number of sites times the squared distance of the centered log table from those of the reversible rules of the same range \cite[Lemma~8.2]{dm}. That reversible neighbor has an explicit local Gibbs law \cite[Lemma~8.3]{dm}. They also give the first of the two estimates for rules that depend on the site \cite[Remark~8.4]{dm}. For a stationary law of positive local flips on a finite graph, Gladden \cite[Proposition~3.2]{gla} bounds the squared mismatches of the local log odds of the law, summed over the edges, by a constant times the entropy production. Lemma~\ref{lem:everylaw} is about the rates and holds for every law.

\subsection{Refreshing a box}
Let \(V\) satisfy part 1 of Lemma~\ref{lem:cubeenergy}, let \(h\) be a field and \(\pi\propto\exp(V+\sum_ih_ix_i)\) on \(Q\). For an integer \(\ell\ge1\) put \(b=HD(2R+1)\ell^{D-1}\).

\begin{lemma}[box comparison]\label{lem:box}
The law \(\pi\) has the following two properties.
\begin{enumerate}
\item Let \(B\) be the part in \(Q\) of a box with sides at most \(\ell\), with \(v\) sites, and let \(p\) be the law of \(\pi\) on \(B\) given the spins on \(Q\setminus B\). For every function \(F\) of the spins on \(B\), with the sum over unordered pairs of words on \(B\) that differ by one flip,
\[
 \mathrm{Var}_pF\le v\,e^{4b}\sum_{z\sim z'}\min(p(z),p(z'))\,(F(z)-F(z'))^2 .
\]
\item Let \(q\) be a positive law on \(Q\), \(G=q/\pi\) and \(\mathcal D=\sum_{z\sim z'}\min(\pi(z),\pi(z'))\big(\rootof{G(z)}{G(z)}-\rootof{G(z')}{G(z')}\big)^2\). Cut \(Q\) by a grid of mesh \(\ell\), keeping partial boxes. Replace in each box the conditional law of \(q\) by that of \(\pi\), with the spins outside the box drawn from \(q\). This changes the sum of the mean spins by at most \(2e^{2b}\ell^D\rootof{n\,\mathcal D}{n 𝒟}\) in total.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Part 1.} Draw \(x\) and \(y\) independently from \(p\) and go from \(x\) to \(y\) by replacing the spins in lexicographic order, skipping agreements. Cauchy's inequality on this path of at most \(v\) steps bounds \(2\mathrm{Var}_pF\) by \(v\) times the sum over all directed steps \(z\to z^i\) of \((F(z)-F(z^i))^2\) times the probability that the path uses the step. At that step let \(e\) be the less probable of \(z,z^i\). It agrees with \(y\) on one side of a cut of \(B\) in the lexicographic order at \(i\), and with \(x\) on the other. Let \(\tilde e\) be the complementary splice. Together with the step it determines \(x\) and \(y\). In \(p(x)p(y)/(p(e)p(\tilde e))\) the fields and all terms on one side of the cut cancel. Each term that crosses the cut contributes at most \(4|J_U|\) to the logarithm.

If two sites of \(U\) lie on different sides, look at the first coordinate in which they differ. In it they bracket \(i\), and they are at most \(R\) apart. So both lie within \(R\) of \(i\) in that coordinate. Hence every crossing \(U\) has a site in one of \(D\) slabs of at most \((2R+1)\ell^{D-1}\) sites each, and the crossing terms have total size at most \(b\). So \(p(x)p(y)\le e^{4b}p(e)p(\tilde e)\). Sum over \(\tilde e\). The two directions of a step cancel the factor 2.

\emph{Part 2.} Let \(p\) and \(q_B\) be the conditional laws of \(\pi\) and \(q\) on a box \(B\), and \(F=\rootof{q_B/p}{q_B/p}\). The mean of \(F^2\) under \(p\) is one, so Cauchy's inequality for \(|F-1|(F+1)\) gives
\[
 \int|F^2-1|\,dp\le\big(4-4(\textstyle\int F\,dp)^2\big)^{1/2}=2\rootof{\mathrm{Var}_pF}{Var_p F} .
\]
The mean spin sum of \(B\) changes by at most \(v\) times this. Average over the spins outside \(B\), drawn from \(q\). In the bound of part 1 the two conditional normalizations then cancel exactly, and what is left is the part \(\mathcal D_B\) of \(\mathcal D\) that belongs to flips in \(B\). So the change is at most \(2v\rootof{ve^{4b}\mathcal D_B}{v e^(4b) 𝒟_B}\) for one box. Sum over the boxes with Cauchy's inequality and \(\sum v^3\le n\ell^{2D}\).
\end{proof}

The path argument in part 1 is not new. It is the canonical-path argument of Jerrum and Sinclair \cite[Section~2, proof of Proposition~2.4]{js} in the form used by Martinelli for the Ising model \cite[Section~6.2, Theorem~6.4]{mar}. Berger, Kenyon, Mossel and Peres \cite[Proposition~1.1]{bkmp} state it through the cut-width of a graph, and Douglas and Mghirbi \cite[Lemmas~4.4 and~4.5]{dm} for finite-range interactions. The results of \cite{mar,bkmp} bound the relaxation of reversible single-spin dynamics, and those of \cite{dm} concern a law without any dynamics. In each of them the constant is explicit in the size of the cut.

\subsection{Finitely many fields}
\begin{lemma}[finitely many fields]\label{lem:window}
Let \(0<w\le1\), \(0<\delta\le2\), \(N=\lceil8/\delta\rceil\), \(t=2w/(N-1)\) and \(h_j=-w+(j-1)t\) for \(1\le j\le N\). Put
\[
 \ell=\max\Big(1,\Big\lceil\frac{256HDR}{\delta^2w}\Big\rceil\Big),\quad b=HD(2R+1)\ell^{D-1},\quad C_w=1+(1+K)e^{2w},\quad
 \theta_w=\frac{(3\delta/32)^2e^{-4b}}{C_w\ell^{2D}} .
\]
Suppose that for each \(j\) there are two laws with full support on \(Q\) whose observed flows at the constant field \(h_j\) balance at every word, and that their mean spin sums differ by at least \(\threequarters\delta n\). Then \(\Sigma_Q\ge\theta_wn\).
\end{lemma}
\begin{proof}
\emph{The price controls \(\mathcal D\).} Fix \(j\), one of the two laws, with marginal \(q\), and \(\pi\propto\exp(V+h_j\sum_ix_i)\) with \(V\) from Lemma~\ref{lem:cubeenergy}. Put \(G=q/\pi\). By \eqref{eq:reference} with errors \(2E_i\) the price is at most \(2(1+K)e^w\Sigma_Q\), since the flows at \(i\) sum to at most \((1+K)e^w\). We claim \(\mathcal D\le C_w\Sigma_Q\).

For a flip \(z\to z'=z^i\) write \(\bar d,\bar d'\) for the two observed rates, \(u=q(z)\bar d\) and \(v=q(z')\bar d'\). Take the scalar product of \((\rootof{q(z)}{q(z)},\rootof{q(z')}{q(z')})\) with the unit vector \((e^{s/2},-1)/\rootof{1+e^s}{1+e^s}\). At \(s=\log(\pi(z')/\pi(z))\) its square is at least half the term of \(\mathcal D\) at this flip. At \(s=\log(\bar d/\bar d')\) it equals \((\rootof{u}{u}-\rootof{v}{v})/\rootof{\bar d+\bar d'}{d̄+d̄'}\). The two values of \(s\) differ by at most \(2E_i\), and the unit vector moves with speed at most \(1/4\) in \(s\). So the term of \(\mathcal D\) is at most
\[
 \frac{4(\rootof{u}{u}-\rootof{v}{v})^2}{\bar d+\bar d'}+E_i^2\,(q(z)+q(z')) .
\]
Sum over the flips, with \(\bar d+\bar d'\ge2e^{-w}\), \eqref{eq:flow} and the bound on the price. This proves the claim. By Lemma~\ref{lem:box} replacing the law \(q\) in the boxes of any grid of mesh \(\ell\) by that of \(\pi\) changes the mean spin sum by at most \(2e^{2b}\ell^D\rootof{n\,C_w\Sigma_Q}{n C_w Σ_Q}\). This holds for both laws at every \(h_j\).

\emph{Choice of the field.} For a box \(S\) let \(d_S\) be the sum of \(|J_U|\) over the sets \(U\) that meet \(S\) and its complement. A site lies within distance \(R\) of a wall for a fraction at most \(2DR/\ell\) of the translations of the grid. So some translation has \(\sum_Sd_S\le2HDRn/\ell\). Fix it for all \(j\). Let \(F_S(h)\) be the log partition function of \(S\) with the terms inside \(S\) and the constant field \(h\). Spins outside \(S\) change the log partition function by at most \(d_S\), after constants are dropped. Its derivative in \(h\) is the mean spin sum, and it is convex. So for all spins outside, the conditional mean spin sums of \(S\) at \(h_j\) lie in one interval of length
\[
 \frac{F_S(h_j+t)+F_S(h_j-t)-2F_S(h_j)}t+\frac{4d_S}t .
\]
Sum the first part over \(S\) and over \(j=1,\dots,N\). Consecutive slopes cancel and leave one slope of \(\sum_SF_S\) minus another, at most \(2n\). So at some \(h_j\) the first part, summed over \(S\), is at most \(2n/N\le\delta n/4\). Since \(N-1\le8/\delta\), we have \(t\ge\delta w/4\), and the second part sums to at most \(32HDRn/(\ell\delta w)\le\delta n/8\).

At this \(h_j\) the sums computed from the box laws of \(\pi\) differ by at most \(\threeeighths\delta n\) for any two laws of the spins outside. The actual sums differ by at least \(\sixeighths\delta n\). So one of the two laws has a replacement error of at least \(\frac3{16}\delta n\), which is at most \(2e^{2b}\ell^D\rootof{n\,C_w\Sigma_Q}{n C_w Σ_Q}\). Square.
\end{proof}

\subsection{End of the proof}
\begin{proof}[Proof of Theorem~\ref{th:grid}, part 1]
Let \(\mu\) be invariant at a constant field. For a function \(f\) of the spins in a finite set \(V'\) the derivative at time zero gives \(\int\sum_{i\in V'}d_i(x)(f(x^i)-f(x))\,d\mu=0\). With \(f\) the indicator of a word on \(Q\), only flips in \(Q\) enter. So the observed flows on \(Q\) balance at every word. If a word had probability zero, balance would give probability zero to its neighbors, and then to all words. So \(\mu\) has full support on \(Q\).

For each of the \(N\) fields the gap sum on \(Q_m\) is at least \(\threequarters\delta|Q_m|\) for all large \(m\). There are finitely many fields, so one \(m_2\) serves them all. For \(m\ge m_2\) Lemma~\ref{lem:window} gives \(\Sigma_{Q_m}\ge\theta_w|Q_m|\). Choose \(m_1\ge m_2\) with \(C_2|\partial Q_m|\le\theta_w|Q_m|/2\) for \(m\ge m_1\). Then Lemma~\ref{lem:cubeenergy} gives \(\mathcal K_{Q_m}\ge8\theta_w|Q_m|/A^2\), and Lemma~\ref{lem:everylaw} gives
\[
 P_{Q_m}(\nu)\ge\frac{8\theta_w}{A^2C_1}\,|Q_m|
\]
for every \(m\ge m_1\), every field with \(|h_i|\le1\) and every law \(\nu\). If \(K=0\), then \(H=0\), all \(E_i\) vanish, and Lemma~\ref{lem:window} shows that the hypothesis cannot hold. Finally \(\ell\le(1+256HDR/\delta^2)/w\), so \(b\le C/w^{D-1}\), and \(\log(1/w)\le w^{-(D-1)}\) absorbs the factor \(\ell^{2D}\).
\end{proof}

\paragraph{When a Gibbs law is given.}
In one case the lower bound is a short step from \cite[Theorem~B(i)]{dmc}, which Section~\ref{sec:related} quotes. Let an energy of bounded range and strength be given. At each constant field in \([-w,w]\) let a bath of single flips, with rates bounded below, leave unchanged the Gibbs law of this energy with the field added. A drive may act too, if its flips are charged separately. Take a large box and two laws with gap \(\delta\) at each field of Lemma~\ref{lem:window}. By convexity, as in that lemma, one of the two has at some field an excess free energy of order at least \(\delta^2w\) per site. So the bath alone lowers the free energy of this law, and produces entropy, at a rate of at least \(c\exp(-C/w^{D-1})\) per site. The bath need not be reversible or local. That paper also describes the earlier history of the mechanism.

\section{Changing fields and errors in the rule}\label{sec:changes}
\subsection{A field that changes}\label{sec:switch}
\begin{proof}[Proof of Proposition~\ref{prop:switch}]
Let \(Q=Q_m\), let \(B_i\) be the set of sites within sup distance \(R\) of \(i\), and \(M=(2R+1)^D\). For a number \(h\) and a site \(i\in Q^\circ\) put
\[
 F_i^h(x)=-x_i\,c_i(x)\,e^{-hx_i} .
\]
This function reads only \(Q\). Under a field with the value \(h\) at \(i\) it is the rate at which \(x_i/2\) grows.

\emph{Movement is paid for.} Let \(P_i(t)\) be the part of \(P_Q(\nu_t)\) from flips at \(i\), and let \(V_i(t)\) be the sum of the absolute net flows \(|u_i(y)-u_i(y^i)|\) over all pairs \(\{y,y^i\}\) of words on \(Q\). The flows at \(i\) add up to at most \(\rho\), so \(V_i^2\le\half\rho P_i\) by Cauchy's inequality, as for \eqref{eq:reference}. Only flips at \(i\) change \(x_i/2\), by at most \(1\), so
\[
 |\nu_tF_i^{h_i(t)}|\le V_i(t).
\]
Now fix the number \(h\). Only flips in \(B_i\) change \(F_i^h\), by at most \(2\rho\). So \(\nu_tF_i^h\) changes at a speed of at most \(2\rho\sum_{j\in B_i}V_j(t)\).

\emph{Two times.} Let \(s,t\in[0,1]\). At every \(x\) the numbers \(F_i^{h_i(t)}(x)\) and \(F_i^{h_i(s)}(x)\) differ by at least \(|h_i(t)-h_i(s)|/e\), and the sign of the difference does not depend on \(x\). So
\[
 \tfrac1e|h_i(t)-h_i(s)|\le|\nu_tF_i^{h_i(t)}|+|\nu_tF_i^{h_i(s)}|\le V_i(t)+V_i(s)+2\rho\int_0^1\sum_{j\in B_i}V_j .
\]
In the last step the second term is compared with its value at time \(s\), where the field at \(i\) is \(h_i(s)\). Integrate over \(s\) and \(t\). This gives \(\operatorname{osc}_i\le2e(1+\rho)\int_0^1\sum_{j\in B_i}V_j\), and hence \(\operatorname{osc}_i^2\le2e^2\rho(1+\rho)^2M\sum_{j\in B_i}\int_0^1P_j\), by Cauchy's inequality. Each \(j\) lies in at most \(M\) sets \(B_i\). Sum over \(i\). This proves part 1 with the constant \(c_0=[2e^2\rho(1+\rho)^2M^2]^{-1}\).

\emph{Switches.} For part 2 take the unit of time centered at a switch. In it \(\operatorname{osc}_i=|h|\) at every site, and for \(m\ge2DR\) at least half of the sites of \(Q_m\) lie in \(Q_m^\circ\). By part 1, which may start at any time, this unit costs at least \(c_0h^2|Q_m|/2\). Before time \(2kT\) there are \(2k-1\ge k\) switches, and their units do not overlap. So the proposition holds with \(c=c_0/2\).
\end{proof}

\subsection{Errors in the rule}\label{sec:errors}
The designs resist static fields and lose the bit when their tiny drive is removed (Proposition~\ref{prop:drive}). What does a rule pay if it must survive \emph{every} small change of its rates? Say that a table \((c'_i)\) is \emph{within} \(r\) of \((c_i)\) if it has the same range and \(c_i\le c'_i\le e^rc_i\) at every site. One common factor in all rates changes no invariant law. So this covers errors of either sign, by factors between \(e^{-r/2}\) and \(e^{r/2}\).

\begin{proposition}[Errors in the rule]\label{prop:errors}
Let \(D\ge2\), \(K\ge0\) and let \(R\ge1\) be an integer. There are \(c>0\) and \(m_1\) such that the following holds for every \(0<r\le1\) and every table on \(\mathbb Z^D\) with these \(K\) and \(R\).
\begin{enumerate}
\item Suppose that for some \(\delta>0\) every table within \(r\) of the given one has, without a field, two invariant laws with gap at least \(\delta\). Then for every field with \(|h_i|\le1\) and every law \(\nu\) there is a cube \(Q\) of side \(4R+1\) with \(P_Q(\nu)\ge cr^2\).
\item Let the table repeat itself after \(\ell\ge1\) sites in every direction. Then it is enough to suppose this of the tables within \(r\) that repeat themselves after \(\ell\) sites too. For every \(m\ge m_1\ell\), every such field and every law \(\nu\) we have \(P_{Q_m}(\nu)\ge cr^2\ell^{-D}|Q_m|\).
\end{enumerate}
\end{proposition}
\begin{proof}
Put \(c=1/(2C_1A^2)\) with \(C_1\) from Lemma~\ref{lem:everylaw}, and suppose that the conclusion of part 1 or of part 2 fails for some field and some \(\nu\). We show first that \(\kappa_{ij}\le r/A\) for all neighbors \(i,j\).

In part 1 let \(Q\) be the cube of side \(4R+1\) around \(i\). Then \(i\) and all its neighbors lie in \(Q^\circ\), and Lemma~\ref{lem:everylaw} gives \(\kappa_{ij}^2\le C_1P_Q(\nu)<r^2/A^2\). In part 2 the number \(\kappa_{ij}\) stays the same when \(i\) and \(j\) move by \(\ell\) sites in one direction. For \(m\ge m_1\ell\) at least \(\half\ell^{-D}|Q_m|\) of the pairs obtained in this way lie in \(Q_m^\circ\), whatever \(i\) and \(j\) are. So \(\half\ell^{-D}|Q_m|\kappa_{ij}^2\le\mathcal K_{Q_m}\le C_1P_{Q_m}(\nu)<C_1cr^2\ell^{-D}|Q_m|\).

Now build one energy as in Lemma~\ref{lem:cubeenergy}, but on the whole grid and from the functions \(a_i\) themselves. It gives numbers \(J_U\) and functions \(a_i^*=\sum_{U\ni i}J_U\prod_{j\in U\setminus\{i\}}x_j\) that read only sites within \(R\) of \(i\), with \(|a_i^*-a_i|\le(A/4)\max_j\kappa_{ij}\le r/4\). Put
\[
 c_i^*=e^{r/4}\,e^{g_i-x_ia_i^*},\qquad\text{so}\qquad c_i\le c_i^*\le e^{r/2}c_i .
\]
For a constant field \(h\) with \(|h|\le r/4\) the table \(e^{r/4}c_i^*e^{-hx_i}\) is within \(r\) of the given one. In part 2 it repeats itself after \(\ell\) sites. So by hypothesis it has two invariant laws with gap at least \(\delta\), and then so has \((c_i^*)\) at the field \(h\). Apply Theorem~\ref{th:grid}, part 1, with \(w=r/4\) to the table \((c_i^*)\), with \(e(1+K)-1\) in place of \(K\). Its proof shows that \(\mathcal K_{Q_m}>0\) for this table and all large \(m\). But its log odds come from one energy, so all circulations vanish. This is a contradiction.
\end{proof}

The hypothesis can be met. Toom's rule in continuous time satisfies it with \(r=\delta=1\), if it follows the majority fast enough (Supplement, Part~I). Part 2 and the designs show a contrast. Keeping the bit against every weak static field can be almost free. Tolerating every error of size \(r\) costs at least order \(r^2\) in a rule that is the same at every site. A rule that repeats itself can do this at a cost \(\varepsilon\) per spin only if its period is at least of order \((r^2/\varepsilon)^{1/D}\). For a rule without any period, part 1 finds one expensive cube and says nothing about the average. The step from tolerance to order \(r^2\) is due to Douglas and Mghirbi \cite[Proposition~2.8]{dm}. They treat synchronous rules with one table for all sites. If such a memory works for every change of size \(r\) and keeps more bits for a long time than their bound allows, it pays at least order \(r^2\) per site at every step. The proof here has the same two cases: every law pays, or a rule with one energy lies within the allowed distance. Our hypothesis is two stationary states, and our rules flip one spin at a time and may vary from site to site.

\section{A small cost means nearly equilibrium}\label{sec:near}
The table alone fixes one local energy, and every law of small cost is close, in relative entropy per site, to the Gibbs law of that energy. No field is written here, because a bounded static field can be made part of the table, with a larger \(K\) and another unit of time.

An \emph{energy of range \(R\)} is a family of numbers \(J_U\), one for each finite set \(U\) of sites, with \(J_U=0\) unless \(U\) has diameter at most \(R\). For a finite set \(S\) let \(\pi_S\) be the Gibbs law with weights \(\exp\sum_{U\subset S}J_U\prod_{j\in U}x_j\), and let \(\nu_S\) be the law of the spins on \(S\) under \(\nu\). For \(B\subset S\) write \(\nu_S(\,\cdot\mid x_{S\setminus B})\) and \(\pi_S(\,\cdot\mid x_{S\setminus B})\) for the laws on \(B\) given the other spins of \(S\). Let \(P_{S,i}(\nu)\) be the part of \(P_S(\nu)\) that belongs to flips at \(i\). Let \(B^+\) be the set of sites within sup distance \(2R\) of \(B\). We write \(\mathrm D(\cdot\,\|\,\cdot)\) for relative entropy and \(\mathrm{TV}\) for total variation distance.

\begin{theorem}[Laws of small cost]\label{th:near}
Let \(D\ge2\), \(K\ge0\) and let \(R\ge1\) be an integer. There are \(H,C>0\) such that every table on \(\mathbb Z^D\) with these \(K\) and \(R\) has one energy of range \(R\), with \(\sum_{U\ni i}|J_U|\le H\) for each site \(i\), and every law \(\nu\), invariant or not, satisfies the following.
\begin{enumerate}
\item \emph{Cubes.} For all \(m,\ell\ge1\),
\[
 \frac{\mathrm D(\nu_{Q_m}\|\pi_{Q_m})}{|Q_m|}\le\frac C\ell+Ce^{C\ell^d}\Big(\frac{P_{Q_m}(\nu)}{|Q_m|}+\frac1m\Big).
\]
If \(P_{Q_m}(\nu)/|Q_m|+1/m\le\eta\le1/2\), the left side is at most \(C(\log(1/\eta))^{-1/d}\).
\item \emph{One block.} For every box \(B\) with sides at most \(\ell\) and every finite \(S\supset B^+\),
\[
 \int\mathrm D\big(\nu_S(\,\cdot\mid x_{S\setminus B})\,\big\|\,\pi_S(\,\cdot\mid x_{S\setminus B})\big)\,d\nu\le Ce^{C\ell^d}\sum_{i\in B^+}P_{S,i}(\nu).
\]
\item \emph{Typical blocks.} Cut \(\mathbb Z^D\) into the cubes of side \(\ell\) whose lowest corners are the points of \(\ell\mathbb Z^D\). If \(m\ge4(\ell+2R)\), then
\[
 \int\mathrm{TV}\big(\nu_{Q_m}(\,\cdot\mid x_{Q_m\setminus B}),\pi_{Q_m}(\,\cdot\mid x_{Q_m\setminus B})\big)^2\,d\nu
\]
is at most \(Ce^{C\ell^d}P_{Q_m}(\nu)/|Q_m|\) on average over the cubes \(B\) with \(B^+\subset Q_m\).
\end{enumerate}
\end{theorem}

If the cost per site is \(\varepsilon\), part 3 is useful for blocks of side up to a small multiple of \((\log(1/\varepsilon))^{1/d}\). The energy comes before the law, the cube and the block, so one energy serves all laws of the rule. As a bound for all tables and such energies, part 1 has the best power of the logarithm. For each \(0<\alpha<d\), and in the plane also for \(\alpha=1\), there are \(K\) and \(R\) for which some tables have laws of arbitrarily small cost \(\eta\) whose left side in part 1 is at least \(c(\log(1/\eta))^{-1/\alpha}\), for every energy of a given size that satisfies part 2 for all laws with a given constant (Supplement, Proposition~\supp{prop:sharp-rate}). This does not exclude a better energy for a single cube. The theorem does not say that two cheap laws agree. Below its critical temperature an Ising model has two Gibbs laws of one energy, and both cost nothing. The theorem also conditions only on the spins seen in the window.

The idea that small production leads to a Gibbs law is old. Holley \cite{holley} showed for an Ising-type dynamics that the free energy never increases, and that it strictly decreases from every translation-invariant law that is not an equilibrium law. In one and two dimensions every stationary law of a stochastic Ising model is a Gibbs law \cite{hs}. K\"unsch \cite{kunsch} treats rules that are not reversible and flip one spin at a time. If one translation-invariant stationary law is Gibbs, then all of them are, with the same potential. Jahnel and K\"oppl \cite{jk} start from an irreversible rule with a stationary Gibbs law and show that a translation-invariant law which loses no relative entropy is Gibbs too. For translation-invariant laws under reversible Ising dynamics without a field, small production also bounds the excess free energy, at every positive temperature \cite{ks}. In all these results a Gibbs law is given. Theorem~\ref{th:near} assumes neither a Gibbs law nor translation invariance.

At cost zero the statement is known: under the hypotheses quoted in Section~\ref{sec:proof}, a translation-invariant stationary law without entropy production is a reversible Gibbs state \cite{mrv}. The bound with the power of the logarithm in part 1 is known when a Gibbs law is given and a bath keeps it stationary. On finite boxes and tori it is then a form of \cite[Theorem~B(i)]{dmc}. In a recent preprint Gladden \cite[Theorem~4.1]{gla} finds the same power on cubic tori of dimension at least two, for any positive law and a given bounded finite-range interaction, from the mean relative entropy of the single-site conditional laws. Here no Gibbs law is given. The energy is read off the table, and its errors are paid for by the cost itself.

\paragraph{Idea of the proof.}
Part~N of the supplement proves Theorem~\ref{th:near} from Section~\ref{sec:proof}. On a box the relative entropy of one conditional law to the other is at most a power of \(\ell\) times the variance in Lemma~\ref{lem:box}. That lemma bounds the variance by single flips, and each flip is paid for by the production or by an error \(E_i\). Cutting a cube into boxes costs \(C/\ell\) per site and gives part 1.

\section{Attractive rules}\label{sec:attractive}
Call a table \emph{attractive} if, with \(x_i\) held fixed, raising other spins does not lower \(c_i\) at \(x_i=-1\) and does not raise \(c_i\) at \(x_i=+1\). So every spin only follows its neighbors, although the rule may still favor one of the two signs. A field preserves this property. The dynamics of a ferromagnetic Ising model is attractive, and so is a majority vote. If such a rule keeps the bit, at fixed \(K\), \(R\) and gap, the natural guess \(w^2\) is a lower bound.

To include rules that are only close to attractive, let \(\beta_i\ge0\) be the least number such that, with \(x_i\) held fixed, raising other spins lowers \(c_i\) at \(x_i=-1\) and raises \(c_i\) at \(x_i=+1\) by a factor of at most \(e^{\beta_i}\). The table is attractive if all \(\beta_i\) vanish.

\begin{theorem}[Attractive and nearly attractive rules]\label{th:attractive}
Let \(D\ge2\), \(K\ge0\), \(0<\delta\le2\) and let \(R\ge1\) be an integer. There is \(c>0\) such that the following holds for every \(0<w\le1\) and every table on \(\mathbb Z^D\) with these \(K\) and \(R\). Suppose that at each of \(\lceil8/\delta\rceil\) equally spaced constant fields in \([-w,w]\), ends included, the evolution has two invariant laws with gap at least \(\delta\). Then there is \(m_1\) such that for every \(m\ge m_1\), every field with \(|h_i|\le1\) and every law \(\nu\), invariant or not,
\[
 P_{Q_m}(\nu)\ \ge\ c\,\max(cw-\bar\beta_m,0)^2\,|Q_m| ,\qquad \bar\beta_m=\frac1{|Q_m|}\sum_{i\in Q_m}\beta_i .
\]
In particular \(P_{Q_m}(\nu)\ge c^3w^2|Q_m|\) if the table is attractive.
\end{theorem}

The two laws are those of Theorem~\ref{th:grid}, part 1. The proof uses Lemmas~\ref{lem:everylaw} and~\ref{lem:cubeenergy}. An attractive rule lies between two reversible ones, and no box has to be refreshed. The theorem also says what a cheap rule needs. If some law costs less than \(c^3w^2/4\) per site on a cube \(Q_m\) with \(m\ge m_1\), then \(\bar\beta_m>cw/2\) on the same cube. So there the rule breaks the order by at least order \(w\) per site on average.

Attractive rules that keep the bit exist. In Toom's rule \cite{toom} each spin follows the majority of itself and its neighbors in two coordinate directions. The rule is attractive. In continuous time, if it follows the majority fast enough, one table keeps two invariant laws with gap at least \(1\) at every constant field in \([-1,1]\). Stability of this kind is not new: Gray \cite{gray} proved a stability theorem for monotone rules in continuous time (see also \cite{sst}). Part~I of the supplement proves the version used here, with the field and with small changes of the rates. By the theorem with \(w=1\), the example costs at least a fixed amount per spin. Whether some attractive rule keeps the bit at a cost of order \(w^2\) is open (Problem~\ref{pr:attractive}).
\begin{proof}
Fix a cube \(Q=Q_m\) with \(n\) sites. Take \(V\) and \(E_i\) from Lemma~\ref{lem:cubeenergy}, and put \(S=\sum_{i\in Q}x_i\) and \(\Pi=\sum_{i\in Q}(E_i+\beta_i)\).

\emph{Two reversible laws bracket every invariant law.} Fix a constant field \(h\) and let \(\pi_\pm\) be the laws on \(Q\) proportional to \(\exp(V+hS\pm\sum_i(E_i+\beta_i)x_i)\). We claim that every law \(\mu\) that is invariant at the field \(h\) satisfies \(\pi_-(S)\le\mu(S)\le\pi_+(S)\). We prove the upper bound. The lower one is the same with all signs changed.

As in the proof of Theorem~\ref{th:grid}, the marginal \(\mu_Q\) has full support and its observed flows balance at every word. So \(\mu_Q\) is the stationary law of the finite chain \(\mathcal O\) on \(Q\) with the observed rates \(\bar c_i(z)e^{-hz_i}\). Here \(\bar c_i(z)\) is a mean of \(c_i(x)\) over configurations \(x\) that have the word \(z\) on \(Q\).

Let \(c_i^+(y)\) be the rate \(c_i\) when the spins on \(Q\) are \(y\) and all spins outside are plus, and put
\[
 q_i(y)=\rootof{c_i^+(y)\,c_i^+(y^i)}{c_i^+(y) c_i^+(y^i)}\;\exp\big([V(y^i)-V(y)]/2\big).
\]
Part 2 of Lemma~\ref{lem:cubeenergy}, for a law whose spins outside \(Q\) are all plus, gives \(|\log c_i^+-\log q_i|\le E_i\). Let \(\mathcal B\) be the chain on \(Q\) with the rates \(q_i(y)e^{-(h+E_i+\beta_i)y_i}\). It is reversible for \(\pi_+\).

Let \(z\le y\) be two words with \(z_i=y_i\). If this spin is minus, then \(\bar c_i(z)\le e^{\beta_i}c_i^+(y)\le e^{E_i+\beta_i}q_i(y)\), by the choice of \(\beta_i\). If it is plus, then \(\bar c_i(z)\ge e^{-\beta_i}c_i^+(y)\ge e^{-E_i-\beta_i}q_i(y)\). So \(\mathcal B\) at \(y\) flips up at least as fast as \(\mathcal O\) at \(z\), and down at most as fast. Hence the two chains can run together on the pairs \(z\le y\). Where the two spins at a site agree, they flip together at the smaller rate, and the faster one flips alone at the rest of its rate. Where they differ, they flip independently. No such flip breaks the order. This finite chain of pairs has a stationary law. Its marginals are stationary for \(\mathcal O\) and \(\mathcal B\), so they are \(\mu_Q\) and \(\pi_+\). Hence \(\mu(S)\le\pi_+(S)\).

\emph{The fields.} Let \(h_1,\dots,h_N\) be the given fields, \(N=\lceil8/\delta\rceil\), and let \(t=2w/(N-1)\) be their distance. Since \(N-1\le8/\delta\), we have \(t\ge\delta w/4\). For all large \(m\) the two laws at each \(h_j\) have mean spin sums on \(Q\) that differ by at least \(\threequarters\delta n\). Let \(F_\pm(h)\) and \(F(h)\) be the log partition functions for \(V+hS\pm\sum_i(E_i+\beta_i)x_i\) and for \(V+hS\). They are convex in \(h\), \(|F_\pm-F|\le\Pi\), \(|F'|\le n\), and \(F_\pm'(h)=\pi_\pm(S)\). By the claim and by convexity
\[
 \tthreequarters\delta n\le F_+'(h_j)-F_-'(h_j)\le\frac{F(h_j+t)+F(h_j-t)-2F(h_j)}t+\frac{4\Pi}t .
\]
Sum over \(j\). Consecutive slopes of \(F\) cancel, and what is left is at most \(2n\le\delta nN/4\). So \(\Pi\ge\delta tn/8\ge\delta^2wn/32\).

\emph{The price.} So \(\sum_iE_i\ge\lambda n\) with \(\lambda=\delta^2w/32-\bar\beta_m\). Take \(c\le\min(\delta^2/64,\,8/(A^2C_1))\). There is nothing to prove if \(\bar\beta_m\ge cw\). Otherwise \(\lambda\ge\delta^2w/64\), and \(\Sigma_Q=\sum_iE_i^2\ge\lambda^2n\) by Cauchy's inequality. For all large \(m\), whatever the \(\beta_i\) are, the face term \(C_2|\partial Q|\) in Lemma~\ref{lem:cubeenergy} is at most \(\half(\delta^2w/64)^2n\), and so at most half of this. So \(\mathcal K_Q\ge8\lambda^2n/A^2\), and Lemma~\ref{lem:everylaw} gives \(P_Q(\nu)\ge8\lambda^2n/(A^2C_1)\). If \(K=0\), all \(E_i\) and \(\beta_i\) vanish, and the bound on \(\Pi\) shows that the hypothesis cannot hold.
\end{proof}

The next section shows how influences against the order make a rule much cheaper than \(w^2\).

\section{How the design works}\label{sec:design}
Parts 2 and 3 of Theorem~\ref{th:grid} need a rule that keeps two stationary states at an exponentially small cost. This section explains the rule and why it works. The proof is in Parts~S, P, I and G of the supplement.

\paragraph{One counter.}
The main idea fits into a small example, which the proofs do not use. A counter holds a number \(y\) between \(0\) and \(2^k-1\), and it has an input \(\sigma=\pm1\). A tick moves \(y\) to \(y+1\) at rate \(e^{\varepsilon\sigma/2}\) and to \(y-1\) at rate \(e^{-\varepsilon\sigma/2}\), as long as \(y\) stays in its range. The input flips at a rate \(\lambda>0\) that does not depend on \(y\). Take \(\varepsilon=k2^{-k}\), so a single tick is hardly biased. The output is the top binary digit of \(y\), read as plus for \(y\ge2^{k-1}\).

\emph{The effect adds up.} Hold \(\sigma\) fixed. The stationary weight of \(y\) is proportional to \(e^{\varepsilon\sigma y}\). The two halves of the range differ by a shift of \(2^{k-1}\), so their weights have the ratio \(e^{\varepsilon2^{k-1}}=e^{k/2}\). The output is wrong with probability \(1/(1+e^{k/2})\).

\emph{The cost does not.} For every \(\lambda\) the stationary state of the pair \((y,\sigma)\) costs at most \(2\varepsilon^2=2k^24^{-k}\). To see this, argue as for \eqref{eq:reference}, with the uniform law as reference. The log ratio of the two rates is \(\pm\varepsilon\) for a tick and zero for a flip of \(\sigma\). Ticks occur at a total rate of at most \(2\cosh(\varepsilon/2)<4\).

So a bias of only \(\varepsilon\) per tick gives a reliable answer when the input is held fixed, and the price is at most of order \(\varepsilon^2\) at any constant rate of input flips. Bennett's Brownian computers \cite{ben} rest on the same trade: a weak force lets a computation drift forward, and the energy lost tends to zero with the speed. The rest of the section builds such a counter from noisy spins that feel the field, and lets cells vote on its input. There the digits are signs of magnets, and a word of signs is not a Markov chain by itself: the rates at which words change can depend on the interval over which one averages. So the proof works with the currents between words.

\paragraph{The plan.}
The grid is cut into equal cells. Each cell holds one sign \(Y\), stored in a magnet. Three signs vote on the next value of \(Y\): the cell's own \(Y\) and those of the next cells in two coordinate directions. This is the voting pattern of Toom's rule, now between cells. Carried out directly, such a vote is strongly irreversible. To make it almost free, the cell carries it out by a long sequence of nearly reversible small steps. Figure~\ref{fig:cell} shows one cell.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
 box/.style={draw=ink,line width=.7pt,rounded corners=2pt,align=center,font=\small,inner sep=5pt},
 lab/.style={font=\footnotesize,align=center,text=slate},
 ar/.style={-{Stealth[length=4.5pt]},line width=.8pt,draw=ink}]
\node[box] (vote) at (0,0) {majority\\of three};
\node[box] (count) at (4,0) {counter\\[3pt]
 \begin{tikzpicture}[baseline]
 \foreach \i in {0,...,5}{\draw[ink,line width=.5pt] (.3*\i,0) rectangle +(.3,.3);}
 \foreach \i in {0,1,2}{\fill[warm!35] (.3*\i+.02,.02) rectangle +(.26,.26);}
 \foreach \i in {3,4,5}{\fill[accent!30] (.3*\i+.02,.02) rectangle +(.26,.26);}
 \node[font=\footnotesize,text=warm] at (.45,-.22) {low};
 \node[font=\footnotesize,text=accent] at (1.35,-.22) {high};
 \end{tikzpicture}};
\node[box] (slow) at (8.05,0) {slow sign \(Y\)\\(coldest magnet)};
\node[box] (load) at (8.05,2.15) {\(k\) exposed magnets\\(they carry the mean spin)};
\draw[ar,draw=warm] (vote) -- node[above,lab,text=warm] {weak drive} node[below,lab,text=warm] {\(\varepsilon=k2^{-k}\)} (count);
\draw[ar] (count) -- node[below,lab] {chain of\\magnets} (slow);
\draw[ar] (count.north east) -- node[pos=.6,left=3pt,lab] {each high\\digit} (load.west);
\draw[ar] (slow.south) -- ++(0,-.75) -| node[pos=.25,below,lab] {own vote} (vote.south);
\draw[ar] (slow.east) -- ++(.7,0) node[right,lab] {votes in\\two other\\cells};
\node[lab] (up) at (-2.75,.75) {\(Y\) of the cell above};
\node[lab] (ri) at (-2.75,-.75) {\(Y\) of the cell\\on the right};
\draw[ar] (up.east) -- (vote.north west);
\draw[ar] (ri.east) -- (vote.south west);
\end{tikzpicture}
\caption{One cell of the design of Part~S. Three slow signs vote on the direction of a weak drive. The drive acts on the low digits of a counter and adds \(\varepsilon\sigma\) to the log odds of a tick, up to \(o(\varepsilon)\), in the averaged flows between words. While the high digits make one step, the low digits make \(2^k\), and the small pushes add up. The high digits set the exposed magnets, which carry the mean spin, and through a chain the slow sign of the cell. Everything except the drive is reversible. In the plane (Part~P) each high digit shows one exposed square of its own magnet instead of setting a further one.}
\label{fig:cell}
\end{figure}

\paragraph{Magnets as bits.}
A bit inside a cell is the majority of a group of \(M\) spins with two long-lived phases, a small magnet. We call the group a \emph{chamber}. Its interactions run along strips of spins, so that they have fixed range although every spin is tied to spins far away in the group. The sign of a chamber flips at a rate of order \(e^{-cM}\), and \(c\) can be chosen. Chambers at four temperatures give four separate time scales. The chambers interact weakly and reversibly. Their interactions give a prescribed energy to every word of chamber signs. All interactions of the design come from an energy, except one small term, the drive. These are the magnets of one cell. Figure~\ref{fig:cell} leaves out the two chains in the second row.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lll@{}}
\toprule
Magnets & Flips & Exposed to the field & Task\\
\midrule
\(8k\) single chambers & ordinary & no, hidden & the word of the counter\\
two chains & fastest & yes & show the drive when a count is completed\\
\(k\) chains & slow & last magnet of each & follow one high digit each, carry the mean spin\\
one chain & slow & yes & pass the last high digit on to \(Y\)\\
\(Y\) & slowest & yes & store the sign of the cell\\
\bottomrule
\end{tabular*}
\end{center}

\paragraph{The counter.}
A word of \(8k\) chambers stores the state of a counter and some marks that organize the carrying. The \(k\) low digits count in binary. The \(k\) high digits fill up one by one, as a row of ones. All ones stands for plus, and none for minus. Words that follow the rules of the counter are legal. They form one long path, on which each step is a single flip, and the low digits run through all their \(2^k\) values between two steps of the high digits. The energy gives a mild preference to each further high digit and a large penalty to each broken rule. Shortcuts are exponentially rare. An illegal word always has a way downhill to a legal one.

\paragraph{The weak drive.}
The flip that completes a count is called a tick. The drive acts on several spins of one chamber, which read the three votes and a signal that a count is complete. On average the unwanted effects cancel up to smaller order, and only the odds of the ticks depend on the majority \(\sigma=\pm1\) of the votes. In the averaged flows between words the drive adds \(\varepsilon\sigma\) to the log odds of a tick, up to an error \(o(\varepsilon)\), with \(\varepsilon=k2^{-k}\). The supplement gives the exact rates of the spins. One tick is hardly biased. But along the path each step of the high digits is preceded by \(2^k\) ticks in the same direction, and the log odds add to \(\varepsilon2^k=k\). This beats the mild preference and all errors, which are smaller multiples of \(k\). So the high digits agree with \(\sigma\), except with probability \(e^{-.1k}\). This is an average over a long interval of time, and the supplement passes to fixed times where it needs them.

The price of the drive is at most quadratic in \(\varepsilon\), up to a power of \(M\). Take the reversible law without the drive as reference in \eqref{eq:reference}. The errors \(e\) vanish except at the driven flips, where they are at most \(\varepsilon\) times a power of \(M\). So the cost per spin is at most a power of \(M\) times \(4^{-k}\).

\paragraph{The slow sign and the votes.}
The last high digit acts through a chain of chambers on \(Y\), the coldest one. So \(Y\) changes much more rarely than the counter runs, and it follows the majority. Cut time into long slabs. A mistake in one cell and one slab has small probability, whatever the state of the cells one slab earlier and whatever the two cells it reads are told. If a cell is wrong without a mistake of its own, then at least two of the three votes were wrong, at that time or one slab earlier. Following the wrong votes back in time gives a finite graph. As for Toom's rule, it can be pruned until its size is at most a constant times the number of mistakes in it. Counting the pruned graphs shows that a given cell is wrong with small probability at all times. The same estimate holds for both signs, and this gives the two stationary states.

\paragraph{Where the field acts.}
The field pushes on every spin, those of the counter included. All chambers of the counter are hidden. The sign of a chamber is the majority of its spins, and each spin of a hidden chamber is itself the product of a fixed number of physical spins. The field that is left on one product is a high power of \(w\), so small that its sum over the hidden spins of a cell is negligible. But a bit that is to be seen in the mean spin must be exposed. Each high digit therefore sets one exposed magnet, and these \(k\) magnets fill a fixed fraction of the cell. They follow the digits and pull back on them only a little. The field on one of them is much weaker than the link that holds it.

\paragraph{Why the exponent is \(D-1\).}
In \(D\) dimensions the strips that connect \(M\) spins take up a volume \(V\) of order \(M^{1+1/d}\log^2M\). The links must beat the field on a chamber without disturbing its phases. This needs
\[
 wV=o(k),\qquad k=o(M),\qquad k\asymp w^{-\alpha}.
\]
With \(k\asymp M^a\) the two conditions read \((1+1/d)\alpha/(1+\alpha)<a<1\). Such an \(a\) exists precisely for \(\alpha<d\). The cost \(4^{-k}\) is then \(\exp(-c/w^\alpha)\). The lower bound sees the same balance from the other side: a region can only resist the field with its surface.

\paragraph{What is hard.}
Three points separate this sketch from a proof.

\emph{Rare events.} The signs change rarely, at rates of order \(e^{-cM}\), and the drive changes these rates by a relative amount \(\varepsilon\), which is itself exponentially small. An error that is small in probability could still decide the vote. Part~S compares the two directions of a flip \emph{relative} to the probabilities of the words, and finds the log odds up to an error \(o(\varepsilon)\). Unwanted contributions of first order in \(\varepsilon\) cancel, because they are added with their signs.

\emph{Feedback.} The cell reads its own earlier output as one of its votes, and the other votes have their own history. The estimates therefore follow a cell together with the two cells it reads, from arbitrary starting states and with arbitrary inputs to those two. The flow is computed with the reading at the moment of the switch. That reading is predicted from the states of the two cells one time lag earlier.

\emph{Space.} All chambers, strips, contacts and votes of a cell must fit into the grid with one fixed range \(R\), for every \(w\), while the exposed magnets keep a fixed share of the volume. In the plane strips must cross. Part~S gives the drawing.

\paragraph{The plane.}
For \(D=2\) the conditions above leave no room at \(\alpha=1\). A different magnet makes the room. Part~P replaces the core of each magnet and its long connections by a fixed stack of squares of side \(t=\lfloor\omega/w\rfloor\), with a small constant \(\omega\). A visible square then sees field work of order at most \(\omega t\). The logarithmic loss for refreshing one square is of order \(t\), and the barrier of the stack grows with the number of squares. This leaves room for \(k\) proportional to \(t\), and the cost falls to \(\exp(-a/w)\).

\paragraph{Why only the plane.}
Refreshing one square costs the estimates a factor exponential in its boundary. The chain from the counter to \(Y\) must win this factor back. Each of its links makes the two ends more independent, by a factor of order \(e^{-ct}\), where \(t\) is the side of a square. In the plane the boundary is of order \(t\), so a fixed number of links is enough. In dimension \(D\) the boundary of a cube is of order \(t^{D-1}\), while a link still gives only \(e^{-ct}\). The chain would need of order \(t^{D-2}\) links, and for \(D\ge3\) our estimates do not allow a chain that grows with \(t\).

\paragraph{From cubes to the grid.}
The design is first built on a finite cube. The spins outside are held fixed, all plus or all minus, and they supply the votes that are missing at the faces. Fix a field and let the cubes grow. Along a common subsequence the two stationary laws have limits, and these are invariant on the grid. Two limits could still agree in the end: an average gap could be carried by cells that move off to infinity. Here every single cell has the same margin, so the gap survives. Part~I gives the details, including the cost of what an observer of a finite cube sees, and Part~G does the same in the plane.

\section{Finite cubes}\label{sec:finite}
The supplement also treats finite cubes. Hold the spins outside a cube fixed, all plus or all minus, and ask that under every static field of size at most \(w\) the two stationary laws have mean spins at least \(\delta\) apart, with \(0<\delta\le2\) fixed. Then each of the two stationary laws without a field pays at least \(c\exp(-C/w^{D-1})\) per spin on all sufficiently large cubes. Fix \(\alpha<D-1\). Designs with a price of at most \(C\exp(-c/w^\alpha)\) exist on arbitrarily large cubes, and on squares they attain the exponent \(1\) (Supplement, Theorem~\supp{th:price}). Attractive rules pay at least order \(w^2\) there too, with explicit constants (Theorem~\supp{th:contrast}). If the bit has to last only for a time \(T\) and the write does not depend on the field, the price at the worst field is at least of order \(q=w^2\min(1,1/T)\), and designs reach \(Cq+C\exp(-c/w^\alpha)\) (Theorem~\supp{th:time}). With nothing held fixed outside, a finite cube has only one stationary law, and the bit must survive for a long time instead. For every \(\beta<D\) there are designs that keep the gap through time \(\exp(N^\beta)\) on all sufficiently large cubes of side \(N\), at a mean price of at most \(C\exp(-c/w^\alpha)+C/T\) over any interval of length \(T\) (Theorem~\supp{th:free}).

The last of the five theorems, Theorem~\supp{th:visible}, is again about the grid. It is a lower bound for rules that keep two laws apart in small balls under every weak local change of energy.

\section{Methods and verification}\label{sec:methods}
The author chose the problem, set the goals and the standard of proof, led the research strategy, and built and directed the multi-agent pipeline in which AI systems worked out most of the arguments, wrote the Lean proof and drafted this paper. The author takes responsibility for the paper. Trust in the formal results rests on the formal definitions and the Lean kernel.

The README of the library says which files hold the definitions. The library uses Lean~4.36.0 and Mathlib at commit \lean{fc4f59e5}. The command \lean{bash scripts/check.sh} builds it and checks that the theorems use no axioms except \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

Thirteen Lean theorems prove what Theorems~\ref{th:grid}, \ref{th:near} and~\ref{th:attractive}, Propositions~\ref{prop:drive}, \ref{prop:switch} and~\ref{prop:errors} and the five theorems and Propositions~\supp{prop:near-reversible} and~\supp{prop:sharp-rate} of the supplement state, for every \(D\ge2\). One more theorem, \lean{attractive_example}, proves what Sections~\ref{sec:errors} and~\ref{sec:attractive} say about Toom's rule (\lean{Attractive/Example/Statement.lean}*). Another, \lean{single_counter}, proves the weights, the error and the cost of the single counter in Section~\ref{sec:design} (\lean{SingleCounter.lean}). The files are in the folder \lean{CostOfMemory}, and those marked * in its subfolder \lean{InfiniteGrid}. Each statement is in the file \lean{Statement.lean} of the folder in the third column of Table~\ref{tab:lean}. The written proofs follow the Lean proof in their main steps, and the supplement lists the places where they differ.

\begin{table}[t]
\small
\caption{The theorems and their statements in Lean.}\label{tab:lean}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lll@{}}
\toprule
Theorem & Statement in Lean & Folder & Proved by\\
\midrule
\ref{th:grid}, part 1, lower bound & \lean{GridConverse} & \lean{Converse}* & \lean{grid_converse}\\
\ref{th:grid}, part 2, designs & \lean{NoExterior.grid} & \lean{CostOfMemory} & \lean{cost_of_memory}\\
\ref{th:grid}, part 3, the plane & \lean{PlanarGrid} & \lean{Plane}* & \lean{planar_grid}\\
Proposition~\ref{prop:drive}, the drive & \lean{DriveNeeded} & \lean{Undriven}* & \lean{drive_needed}\\
Proposition~\ref{prop:drive}, in the plane & \lean{PlanarDriveNeeded} & \lean{Undriven}* & \lean{planar_drive_needed}\\
Proposition~\ref{prop:switch}, a changing field & \lean{MovingField} & \lean{Moving}* & \lean{moving_field}\\
Proposition~\ref{prop:switch}, its laws & \lean{MovingLaws} & \lean{Moving}* & \lean{moving_laws}\\
\ref{th:near}, laws of small cost & \lean{NearGibbs} & \lean{Visible}* & \lean{near_gibbs}\\
\ref{th:attractive}, nearly attractive & \lean{NearlyAttractiveGrid} & \lean{NearlyAttractive}* & \lean{nearly_attractive_grid}\\
Proposition~\ref{prop:errors}, errors in the rule & \lean{ErrorsPaid} & \lean{Errors}* & \lean{errors_paid}\\
\midrule
\supp{th:contrast}, attractive rules, finite & \lean{AttractivePrice} & \lean{CostOfMemory} & \lean{cost_of_memory}\\
\supp{th:price}, stationary price & \lean{StationaryPrice} & \lean{CostOfMemory} & \lean{cost_of_memory}\\
\supp{th:time}, price over time & \lean{PriceOverTime} & \lean{CostOfMemory} & \lean{cost_of_memory}\\
\supp{th:free}, no exterior input & \lean{NoExterior.free} & \lean{CostOfMemory} & \lean{cost_of_memory}\\
\supp{th:visible}, two laws, changed energy & \lean{VisibleConverse} & \lean{Visible}* & \lean{visible_converse}\\
Proposition~\supp{prop:near-reversible}, near one energy & \lean{NearReversible} & \lean{Reversible}* & \lean{near_reversible}\\
Proposition~\supp{prop:sharp-rate}, the power is best & \lean{SharpRate} & \lean{Sharp}* & \lean{sharp_rate}\\
\bottomrule
\end{tabular*}
\end{table}

\section{Conclusion and open problems}
A bit can be kept against a weak static field almost for free, and never for free. The surface of a region of side \(1/w\) sets the exponent. We prove the low price for this demand only. At fixed range and rate bounds, spins that only follow their neighbors, a field that moves, and errors in a rule that repeats itself after few sites all bring back a price of quadratic form. Problems~\ref{pr:attractive} and~\ref{pr:switch} ask whether two of these prices can be reached.
\begin{enumerate}
\item Is the exponent \(D-1\) attained for \(D\ge3\)? Section~\ref{sec:design} says where the planar design stops.
\item Is the endpoint \(\beta=D\) attained? That is, can a cube without exterior input keep the gap through \(\exp(cN^D)\) for some \(c>0\) at the prices of Theorem~\supp{th:free} of the supplement?
\item Fix \(K\), \(R\) and \(\delta\) as in Theorem~\ref{th:grid}, part 3. Consider the tables on \(\mathbb Z^2\) with these \(K\) and \(R\) that have, under every field with \(|h_i|\le w\), two invariant laws with gap at least \(\delta\). At one field, charge such a pair the larger of its two numbers \(\limsup_mP_{Q_m}(\mu^\pm)/|Q_m|\), and take the infimum over the pairs. The price of the table is the supremum of this over the fields. Let \(p(w)\) be the infimum of the price over the tables. By the theorem \(e^{-b/w}\le p(w)\le e^{-a/w}\) for \(w\le w_0\). Does \(w\log(1/p(w))\) converge as \(w\) tends to zero, and to what limit?
\item\label{pr:attractive} Is there an attractive rule on the grid that keeps the bit at a cost of order \(w^2\)? By Theorem~\ref{th:attractive} none of fixed range and rate bounds costs less than that order. A candidate is the two-temperature Ising rule of \cite{slk} without its field, with our field added as in Section~\ref{sec:grid}. It is attractive. Its log odds are within order of the temperature difference of those of one Ising energy, so on large cubes its stationary laws cost at most order of the square of that difference per spin (Supplement, Proposition~\supp{prop:near-reversible}). What is open is whether it has two stationary states in all constant fields up to some multiple of the difference. The simulations in \cite{slk} suggest this. They follow finite droplets of the favored phase, and there the field acts inside the heat-bath rates.
\item Can a rule that is the same at every site do as well as our designs?
\item\label{pr:switch} What does the bit cost when the field changes in time? Let the field switch between \(w\) and \(-w\) every \(T\ge1\) units of time. By Proposition~\ref{prop:switch} every rule then pays at least order \(w^2/T\) on average. Is there a rule that has, under this field, two laws that repeat with period \(2T\) and keep a fixed gap at every time, at an average cost of this order? A rule that also keeps the bit in the static fields of Theorem~\ref{th:grid} pays at least the larger of this and \(c\exp(-C/w^{D-1})\). For such a rule a cost of order \(w^2/T\) is therefore possible only if \(T\) is at most exponential in \(1/w^{D-1}\). Our designs are proved to keep the bit only against static fields. In simulations of the planar kinetic Ising model in a square-wave field \cite{korniss} there is a phase in which the magnetization averaged over a period is not zero. Here the gap has to last at every time, and the question is the least cost.
\end{enumerate}

\end{document}